\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[margin=28mm,top=27mm,bottom=27mm,headheight=15pt,headsep=11pt,
            footskip=24pt]{geometry}
\usepackage{xcolor,fancyhdr}
\usepackage{titlesec}
\usepackage{tikz}
\usepackage{hyperref}
\definecolor{sea}{HTML}{007874}
\definecolor{pale}{HTML}{E4F4F1}
\definecolor{gridgray}{HTML}{A8BCC3}
\definecolor{ink}{HTML}{173D52}
\definecolor{muted}{HTML}{455D69}
\fancypagestyle{first}{\fancyhf{}%
  \fancyfoot[C]{\small\thepage}}
\titleformat{\section}{\large\bfseries\color{ink}}{\thesection.}{0.55em}{}
\titlespacing*{\section}{0pt}{2.0ex plus .5ex minus .2ex}{1.0ex}
\newtheorem{theorem}{Theorem}
\newtheorem*{atomicdecomp}{Atomic decomposition theorem}
\newtheorem*{bogovskii}{Bogovski\u{\i}'s theorem}
\newtheorem*{boundaryhardy}{Boundary Hardy inequality}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{0.7em}{}
\titlespacing*{\subsection}{0pt}{1.6ex plus .3ex minus .2ex}{.55ex}
\numberwithin{equation}{section}
\newcommand{\op}{\mathrm{op}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\absb}[1]{\left\lvert #1\right\rvert}
\newcommand{\normb}[1]{\left\lVert #1\right\rVert}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}
\newcommand{\HH}{\mathcal H^1}
\newcommand{\W}{\dot W^{1,2}}
\newcommand{\B}{\mathcal B}
\newcommand{\T}{\mathcal T}
\newcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\newcommand{\F}{\mathcal F}
\newcommand{\av}[2]{\langle #1\rangle_{#2}}
\newcommand{\dx}{\,dx}
\newcommand{\ds}{\,ds}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\abs}[1]{\lvert #1\rvert}
\DeclareMathOperator{\Lip}{Lip}
\DeclareMathOperator{\diver}{div}
\DeclareMathOperator{\dist}{dist}
\newcommand{\step}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}

\begin{document}
\title{$\HH(\R^2)$ consists of sums of two Jacobians}
\date{December 17, 2026}
\author{Sauli Lindberg}
\maketitle
\begin{abstract}
We report an AI generated proof of the claim that the real-variable Hardy space $\HH(\R^2)$ consists of sums of two Jacobians of Sobolev mappings. This is a preliminary version of the paper; we intend to write a polished one in the near future.
\end{abstract}

\section{Introduction}\label{sec:intro}
For a planar map $u=(a,b)$, consider the Jacobian determinant
\[
 Ju=J(a,b)=\det Du=\partial_1 a\,\partial_2 b-\partial_2 a\,\partial_1 b .
\]
We denote by $\W(\R^2;\R^2)$ the homogeneous Sobolev space of locally
$W^{1,2}$ maps with square-integrable gradient, modulo constants. We use the Frobenius norm on matrices, so
$\abs{Du}^2=\abs{\nabla a}^2+\abs{\nabla b}^2$.
For $u\in\W(\R^2;\R^2)$, the Cauchy--Schwarz inequality immediately
gives $Ju\in L^1(\R^2)$. This and many other results in this paper generalize readily to higher dimensions. We confine ourselves to formulating the planar versions of the results.

In 1993 Coifman, Lions, Meyer and Semmes~\cite{CLMS} proved that in fact
$Ju$ belongs to the \emph{real-variable Hardy space} $\HH(\R^2)$. In order to define it we fix $\eta\in C_c^\infty(\R^2)$ with $\int_{\R^2}\eta\dx\ne0$, put
$\eta_t(x)=t^{-2}\eta(x/t)$ for $x\in\R^2$ and $t>0$, set
\[
 \HH(\R^2)=\bigl\{f\in\mathcal S'(\R^2):
       \sup_{t>0}\abs{f*\eta_t}\in L^1(\R^2)\bigr\}
\]
and endow $\HH(\R^2)$ with the norm $\norm{f}_{\HH}=\norm{\sup_{t>0}\abs{f*\eta_t}}_{L^1}$
(see, e.g., \cite[Chapter~III]{Stein1993} and \cite[\S2.1]{Grafakos}).
The Jacobians also satisfy $\norm{Ju}_{\HH}\le C\norm{Du}_2^2$ with a universal
constant $C>0$. This Hardy space estimate was motivated by
M\"uller's higher integrability result for Jacobians~\cite{Muller}:
if $u\in W^{1,2}(\Omega;\R^2)$ and $Ju\ge0$ a.e. in an open set
$\Omega\subset\R^2$, then
$Ju\log(2+Ju)\in L^1_{\mathrm{loc}}(\Omega)$, in analogy with
Stein's classical $L\log L$ theorem~\cite{Stein}.

Coifman et al.\ also proved an analogue of the atomic decomposition
of $\HH$ (recalled in Section~\ref{sec:atoms}), with Jacobians in place of atoms: every $f\in\HH(\R^2)$
admits a representation
\begin{equation}\label{eq:jacobian-decomposition}
 f=\sum_{j=1}^{\infty} c_j Ju_j \quad\text{in }\HH(\R^2),\qquad
 \norm{Du_j}_2\le 1,\qquad
 \sum_{j=1}^{\infty}\abs{c_j}\le C\norm f_{\HH(\R^2)} .
\end{equation}
Here $c_j\in\R$ and $u_j\in\W(\R^2;\R^2)$; see
\cite[p.~258 and Theorem~III.2]{CLMS} and \cite[pp.~17--18]{Lindberg}.
Thus $\HH$ is the smallest Banach space of distributions containing
the range of $J$ with a uniform bound on the Jacobians of maps with
$\norm{Du}_2\le1$. The decomposition \eqref{eq:jacobian-decomposition}
is a \emph{weak factorization} of $\HH(\R^2)$ in terms of
Jacobians. Hyt\"onen~\cite[p.~379, Theorem~3.2.1]{Hytonen} proved an
analogue of \eqref{eq:jacobian-decomposition} for $L^p(\R^2)$,
$1<p<\infty$. In fact, both decompositions hold in every dimension
$n\ge2$.

Coifman et al. asked whether the series in
\eqref{eq:jacobian-decomposition} can be replaced by a single Jacobian. The prescribed Jacobian equation $Ju=f$ also has a classical theory in bounded domains starting from the seminal works of Moser and Dacorogna-Moser in~\cite{Moser,DM} and reviewed in~\cite{CDK}. In the original formulation, Coifman et al.\ asked whether $J$ maps the \emph{inhomogeneous}
space $W^{1,2}(\R^2;\R^2)$ onto $\HH(\R^2)$~\cite[p.~258]{CLMS}. The present author used Baire category techniques and scaling arguments to answer this version of the question in the negative \cite{Lindberg17}. It remained open, however, whether the Jacobian
maps the \emph{homogeneous} Sobolev space $\W(\R^2;\R^2)$ onto
$\HH(\R^2)$. Coifman et al.\ also pointed out that the surjectivity
question arises naturally for various other compensated compactness
quantities on $\R^n$.

To the author's knowledge, the only previously known examples of
(naturally arising) compensated compactness quantities mapping onto $\HH(\R^n)$ occur in
dimension one. Denoting the Hilbert transform by $H$, the quadratic map $Q \colon L^2(\R) \to \HH(\R)$, $Q \omega = (H\omega)^2-\omega^2$, is not surjective, but the polarization
\begin{equation} \label{eq:Polarization}
 (\omega,\gamma)\mapsto H\omega\,H\gamma-\omega\gamma = \frac{1}{2} (Q(\omega+\gamma)-Q\omega-Q\gamma)
\end{equation}
and the operator $(\omega,\gamma) \mapsto \omega H \gamma + \gamma H \omega$ do map $L^2(\R)\times L^2(\R)$ onto $\HH(\R)$. These folklore results are direct reflections of the factorization properties of the analytic extension of $f+iHf$ to the upper half plane for $f\in\HH(\R)$; see~ \cite[Proposition~A.1]{Lindberg23}.

In 1997, Iwaniec outlined a strategy for
proving that the Jacobian is surjective and that $J\colon\W(\R^2;\R^2)\to\HH(\R^2)$ has a continuous right
inverse~\cite{Iwaniec97}, reducing the latter conjecture to the following three sub-claims:
\begin{enumerate}
\item[(i)] Every energy-minimal solution (i.e. mapping $u \in\dot{W}^{1,2}(\R^2,\R^2)$ with $\int_{\R^2} \abs{Du}^2 dx = \min \{\int_{\R^2} \abs{Dv}^2: Jv=Ju\}$) satisfies $\int_{\R^2} \abs{Du}^2 dx \leq C \norm{Ju}_{\HH}$.

\item[(ii)] For every $f\in\HH(\R^2)$ there is a unique energy-minimal
solution $u_f$ of $Ju_f=f$, modulo rotations of $u_f$.

\item[(iii)] There exist rotations $R_f\in SO(2)$ such that
$f\mapsto R_f u_f$ is a continuous right inverse of $J$.
\end{enumerate}
In~\cite{Lindberg,Lindberg23}, the present author used Banach space geometry to study claim (i) (and an analogue for various other compensated compactness quantities), in particular identifying a large class of energy-minimal solutions for which the estimate holds. In~\cite{GKL}, Guerra, Koch and the author showed that claim (i) is, in fact, \emph{equivalent} to surjectivity. The result is an example of our nonlinear versions of the Banach--Schauder open mapping theorem. In~\cite[Theorem~D]{GKLmin}, Guerra, Koch and the author disproved claim (ii), rendering claim (iii) obsolete. Claim (i) remained open, however.

Suragan recently reported that the Jacobian does \emph{not} map
$\dot W^{1,n}(\R^n;\R^n)$ onto $\HH(\R^n)$ for any $n\ge2$~\cite[Theorem~1.1]{Suragan}. The counterexample is a continuous,
compactly supported function of integral zero that cannot be a
single Jacobian even locally near the origin.

Suragan's preprint left open the question addressed here:
\emph{is every $f\in\HH(\R^2)$ a sum of two Jacobians?}
The present author raised this question in his dissertation
\cite[p.~47]{Lindberg}; see also e.g.~
\cite[Corollary~1.11 and Propositions~5.4--5.5]{Lindberg23}. Furthermore, a natural analogue of the one-dimensional results for the Hilbert
transform would be that $J\colon\W(\R^2;\R^2)\to\HH(\R^2)$ \emph{is not
surjective but every element of $\HH(\R^2)$ is, indeed, a sum of two Jacobians}. Indeed, for $u,v\in\W(\R^2;\R^2)$ we identify $u=(u_1,u_2)$ with $u_1+iu_2$ and similarly for $v$. We write
$u_z=\tfrac12(\partial_1-i\partial_2)u$ and $u_{\bar z}=\tfrac12(\partial_1+i\partial_2)u$. The operator $u \mapsto u_{\bar{z}} \colon \dot{W}^{1,2}(\R^2,\R^2) \to L^2(\R^2,\R^2)$ is an isomorphism. Since the Beurling transform $\mathcal S$ satisfies
$\mathcal S u_{\bar z}=u_z$, we obtain
\[
 Ju=\abs{u_z}^2-\abs{u_{\bar z}}^2
   =\abs{\mathcal S\omega}^2-\abs{\omega}^2 =: Q \omega,\qquad
 \omega=u_{\bar z}\in L^2(\R^2;\R^2).
\]
If, furthermore, $\gamma = v_{\bar{z}} \in L^2(\R^2;\R^2)$, we can write $J(u_1,v_2) + J(v_1,u_2) = J(u+v)-Ju-Jv=Q(\omega+\gamma)-Q\omega-Q\gamma$. Thus, $Q \colon L^2(\R^2;\R^2) \to \HH(\R^2)$ is not surjective and the two-Jacobian case amounts to the question whether the 2D analogue $(\omega,\gamma) \mapsto \tfrac{1}{2} (Q(\omega+\gamma)-Q\omega-Q\gamma)$ of \eqref{eq:Polarization} is surjective.

We answer the question about sums of two Jacobians affirmatively and obtain a bound on the total Dirichlet energy.

\begin{theorem}\label{thm:main}
For every $f\in\HH(\R^2)$ there exist
$u,v\in\W(\R^2;\R^2)$ such that
\begin{equation}\label{eq:goal}
 Ju+Jv=f,\qquad
 \int_{\R^2}\bigl(\abs{Du}^2+\abs{Dv}^2\bigr)\dx
 \le C\norm{f}_{\HH(\R^2)}.
\end{equation}
The constant $C$ is independent of $f$.
\end{theorem}

\subsection{Overview of the proof of Theorem~\ref{thm:main}}\label{sec:overview}
We replace the two-Jacobian equation $Ju+Jv=f$ by an equivalent equation that is bilinear in the unknowns, as follows. For $u=(P_1,U_1)$ and $v=(P_2,U_2)$, put $P=(P_1,P_2)$ and $U=(U_1,U_2)$. Then
\begin{equation}\label{eq:reorder}
 \begin{aligned}
 Ju+Jv&=J(P_1,U_1)+J(P_2,U_2)=:\B(P,U),\\
 \abs{Du}^2+\abs{Dv}^2&=\abs{DP}^2+\abs{DU}^2.
 \end{aligned}
\end{equation}
We will first choose $P$ and then solve the linear equation $\B(P,U)=f$ for $U$.

We apply the classical atomic decomposition of $\HH(\R^2)$ to the
datum $f$, writing $f=\sum_i c_i a_i$ with
$\sum_i\abs{c_i}\le C\norm f_{\HH}$; see Section~\ref{sec:atoms}.
The challenge is to represent this sum by just two Jacobians even
when the supports of the atoms overlap.

Consider one term $f=ca$, $c\ne0$. An atom $a$ vanishes off
an axis-parallel square $I$ of side $r$, has integral zero and satisfies
$\norm a_\infty\le r^{-2}$. Rotating $x-x^0$ by a quarter turn, where
$x^0$ is the centre of $I$, and scaling by a factor $L>0$ gives a
divergence equation on $I$:
\[
 P(x)=L\bigl(-(x_2-x^0_2),\,x_1-x^0_1\bigr),\qquad
 \B(P,U)=L\diver U.
\]
Since $\int_I f=0$, \hyperref[thm:bogovskii]{Bogovski\u{\i}'s theorem}
gives a solution $U$ with zero trace. Extend $U$ by zero and cut off
$P$ smoothly so that $\abs{DP}\le CL$ and $P$ vanishes outside
$2I$, the concentric square of side $2r$.
The energy bounds for
$P$ and $U$ are $CL^2r^2$ and $C\abs c^2/(L^2r^2)$, respectively.
Choosing $L=\sqrt{\abs c}/r$ balances them at $C\abs c$.

For overlapping atoms, adding the pairs $(P,U)$ and $(P',U')$
introduces the cross terms
$\B(P,U')+\B(P',U)$. We therefore update a single pair locally.
To change the datum on a square by a function $G$ of mean zero,
first replace $P$ by $\widetilde P$ with the same boundary values.
Then add to $U$ a correction $V$ with zero trace, solving
\[
 \B(\widetilde P,V)=G-\B(\widetilde P-P,U).
\]
Since $\widetilde P-P$ vanishes on the boundary, the right-hand side
has mean zero (Lemma~\ref{lem:cancel}). By bilinearity the new pair
gives exactly $\B(P,U)+G$.

Lemma~\ref{lem:local} lets us choose $\widetilde P$ \emph{before} we
know the error on the right. Even for constant boundary data, we can
make $\widetilde P$ affine and invertible on each triangle by allowing
folds along edges (Section~\ref{sec:geometry}). In Section~\ref{sec:local}
we choose edge fluxes so the error has mean zero on each triangle,
then solve a divergence equation on each triangle separately.

We first work with dyadic averages of a finite sum of atoms.
Section~\ref{sec:stopping} recovers these averages in stages, using
thresholds $\lambda_k$ with fixed ratio $R=\lambda_{k+1}/\lambda_k\ge2$.
At stage $k$ we select disjoint squares on each of which the change
in the datum has integral zero. Write $\Omega_k$ for their union.
The key bound is $\sum_k\lambda_k\abs{\Omega_k}\le C\sum_i\abs{c_i}$.

Write $(P_k,U_k)$ for the pair of maps after stage $k$ of
Section~\ref{sec:iteration}. Here $k$ labels a stage, whereas the
indices in \eqref{eq:reorder} label scalar components. We use
$L=\sqrt{\lambda_k}$ on $\Omega_k$. A point can undergo many
corrections. Section~\ref{sec:energy} estimates
$\lambda_k^{-1}\int_{\Omega_k}\abs{DU_k}^4\dx$ so that the previous
stage contributes with a small factor $\lambda_{k-1}/\lambda_k$.
We count the energy at each point only at its last correction.
Finally we refine the grid and then let the number of atoms increase
(Section~\ref{sec:limits}). Weak continuity of Jacobians in distributions
preserves the equation, and lower semicontinuity preserves the bound.

\begin{samepage}
\step{Conventions}
Write $\av gE=\abs E^{-1}\int_E g$ for an area or edge average,
using length on edges. Write $X\lesssim Y$ for $X\le CY$ with an
absolute constant, and $X\asymp Y$ for both inequalities. The letters $c,C$ in estimates denote positive constants
that may change from line to line. Dependence on $R$ will be explicit
until we fix it in \eqref{eq:choice}. A square denotes its interior in Sobolev statements;
its boundary is included when discussing traces or the geometry of
a subdivision.
\end{samepage}

\section{Preliminaries}\label{sec:prelim}

The atomic decomposition expresses the datum as a sum of functions
of mean zero on squares. This cancellation is precisely what we need
to solve a divergence equation with zero boundary values. We recall
how the estimates scale on squares and triangles, and why changing
$P$ while keeping its boundary values preserves the integral of
$\B(P,U)$ for fixed $U$. Hardy's inequality will control the
corrections near the boundary.

\subsection{The atomic decomposition of \texorpdfstring{$\HH(\R^2)$}{H1(R2)}}\label{sec:atoms}

An \emph{atom} (or $\infty$-atom) is a
measurable function $a\colon\R^2\to\R$ for which there is an
axis-parallel square $I$ such that
\[
 a=0\ \text{a.e.\ outside }I,\qquad
 \int_I a\dx=0,\qquad
 \norm a_\infty\le\frac{1}{\abs I}.
\]
If $I$ has side length $r$, then $\norm a_1\le1$ and
$\norm a_2\le r^{-1}$. The square $I$ need not belong to any
prescribed dyadic grid (see Section~\ref{sec:mesh}).

We use Latter's higher-dimensional extension of Coifman's atomic
decomposition theorem in the case $n=2$; see \cite[p.~93]{Latter} and
\cite[p.~16, Definition~2.12 and Theorem~2.13]{Lindberg}.

\begin{atomicdecomp}
For every $f\in\HH(\R^2)$ there are atoms $a_i$ and coefficients
$c_i\in\R$ such that
\[
 f=\sum_{i=1}^{\infty}c_i a_i\quad\text{in }\HH(\R^2),\qquad
 \sum_{i=1}^{\infty}\abs{c_i}\le C_{\rm at}\norm f_{\HH(\R^2)}.
\]
Conversely, every such series with $\sum_i\abs{c_i}<\infty$
converges in $\HH(\R^2)$, and its sum satisfies
$\norm f_{\HH(\R^2)}\le C\sum_i\abs{c_i}$.
\end{atomicdecomp}

We will use the size and cancellation conditions at different
scales in Section~\ref{sec:dyadic}. On squares smaller than $I$ we
bound averages of $a$ by $\abs I^{-1}$. On any square containing
$I$ the average of $a$ vanishes.

\subsection{The divergence equation and its scaling}

Let $G\subset\R^2$ be a bounded domain. In our applications, $G$ is
the interior of a square or of a nondegenerate triangle.
We write $L^p_0(G)$ for the scalar $L^p$ functions of integral zero
and $W^{1,p}_0(G)$ for the closure of $C^\infty_c(G)$ in $W^{1,p}(G)$.

\phantomsection\label{thm:bogovskii}
\begin{bogovskii}
Let $1<p<\infty$ and let $\widehat G$ be the unit square or a fixed
nondegenerate triangle in $\R^2$. Suppose $G=B\widehat G+b$, where
$B$ is an invertible $2\times2$ matrix and $b\in\R^2$. There exists
a bounded linear operator
\[
 \mathfrak D_{G,p}:L^p_0(G)\longrightarrow W^{1,p}_0(G;\R^2)
\]
such that, for every $g\in L^p_0(G)$, the field $w=\mathfrak D_{G,p}g$
satisfies
\begin{equation}\label{eq:bog}
 \diver w=g\quad\text{in }G,\qquad
 \norm{Dw}_{L^p(G)}\le C_{p,\widehat G}\,\kappa(B)\norm{g}_{L^p(G)} .
\end{equation}
Here $\kappa(B)=\norm{B}_{\op}\norm{B^{-1}}_{\op}$, where
$\norm{\cdot}_{\op}$ denotes the Euclidean operator norm. The constant
$C_{p,\widehat G}$ depends only on $p$ and the reference domain.
\end{bogovskii}

\begin{proof}
The reference domain $\widehat G$ is star-shaped with respect to a ball.
Hence \cite[Theorem~3.1 and its proof, with weight $1$]{DLG} gives
the required operator on $\widehat G$.

Set $\hat g(\hat x)=g(B\hat x+b)$ and let
$\hat w=\mathfrak D_{\widehat G,p}\hat g$.
Define $w(B\hat x+b)=B\hat w(\hat x)$. The change
of variables preserves the zero-mean condition and the zero trace.
Since
\[
 Dw(x)=B\,D\hat w(\hat x)\,B^{-1},\qquad
 \tr(Dw(x))=\tr(D\hat w(\hat x)),
\]
we have $\diver w=g$. The factor $\abs{\det B}^{1/p}$ in the
gradient norm cancels the inverse factor in $\norm{\hat g}_p$.
This proves \eqref{eq:bog}. The construction is linear in $g$, and
Poincar\'e's inequality gives boundedness in the full Sobolev norm.
\end{proof}

We use only $p=2$ and $p=4$. On squares we can take $\kappa(B)=1$.
On triangles with a fixed positive lower angle bound, $\kappa(B)$
is uniformly bounded: two edge vectors from one vertex have lengths
comparable to the diameter, and the absolute value of their determinant
is comparable to its square. These are the only cases used below.

\subsection{Cancellation on a square}
The following lemma specifies a compatibility condition that is used in the iteration. The old
$U$ need not have zero trace on a smaller square; only the difference
between the new and old $P$ will have zero trace there.

\begin{lemma}\label{lem:cancel}
Let $S\subset\R^2$ be a square. If $a\in W^{1,2}_0(S)$ and
$b\in W^{1,2}(S)$, then
$\int_S J(a,b)\dx=0$. The conclusion also holds with the roles
of $a$ and $b$ interchanged.
\end{lemma}
\begin{proof}
For $a\in C^\infty_c(S)$, integration by parts in distributions gives
\[
 \int_S J(a,b)\dx
 =-\langle\partial_1\partial_2 b,a\rangle
   +\langle\partial_2\partial_1 b,a\rangle=0 .
\]
Choose $a_j\in C^\infty_c(S)$ converging to $a$ in $W^{1,2}$.
The error is bounded by
$\norm{\nabla(a_j-a)}_2\norm{\nabla b}_2$ by Cauchy--Schwarz.
Finally $J(b,a)=-J(a,b)$.
\end{proof}

\subsection{The boundary Hardy inequality and zero extensions}

\begin{boundaryhardy}
Let $S\subset\R^2$ be an open square and set
$d(x)=\dist(x,\partial S)$ for $x\in S$. Then every
$w\in W^{1,4}_0(S;\R^2)$ satisfies
\begin{equation}\label{eq:hardy}
 \int_S\frac{\abs{w(x)}^4}{d(x)^4}\dx
 \le \left(\frac43\right)^4\int_S\abs{Dw(x)}^4\dx .
\end{equation}
\end{boundaryhardy}

\begin{proof}
Set $u=\abs w$. By the Sobolev chain rule, $u\in W^{1,4}_0(S)$ and
$\abs{\nabla u}\le\abs{Dw}$ almost everywhere. Since $S$ is convex,
the sharp scalar Hardy inequality of Marcus, Mizel and Pinchover
\cite[Appendix~A, Theorem~11]{MMP} with $p=4$ gives
\[
 \int_S\frac{u^4}{d^4}\dx
 \le \left(\frac43\right)^4\int_S\abs{\nabla u}^4\dx
 \le \left(\frac43\right)^4\int_S\abs{Dw}^4\dx .
 \qedhere
\]
\end{proof}

If $T\subset S$ and $z\in W^{1,p}_0(T)$, its extension by zero
belongs to $W^{1,p}_0(S)$, and its weak gradient is the extension
by zero of $Dz$. Indeed extend a sequence from $C^\infty_c(T)$
and pass to its Sobolev limit. We use the same observation when
$S$ is replaced by the whole plane. In particular no derivative
measure is introduced on the edges of a zero-trace piece.

\section{Choosing the first two coordinates}\label{sec:geometry}

We state a local solvability assertion on the equation $\B(P,V) = h$; note that we choose $P$ before fixing
the datum $h$.

\begin{lemma}[Local replacement]\label{lem:local}
Let $S$ be a square, $L>0$, and $P_*:\overline S\to\R^2$ satisfy
$\Lip(P_*)\le L$. There exists $P:\overline S\to\R^2$ with
\begin{equation}\label{eq:trace}
 P=P_*\ \text{on }\partial S,\qquad
 \Lip(P)\le C_0 L,\qquad \norm{DP}_{L^\infty(S)}\le C_0 L
\end{equation}
such that for every $h\in L^4_0(S)$ there is a
$V\in W^{1,4}_0(S;\R^2)$ satisfying
\begin{equation}\label{eq:local}
 \B(P,V)=h\quad\text{a.e. in }S,\qquad
 \norm{DV}_{L^4(S)}\le C_1 L^{-1}\norm{h}_{L^4(S)}.
\end{equation}
The constants $C_0,C_1\ge1$ are absolute. For fixed $P$ the construction
of $V$ is linear in $h$.
\end{lemma}

The map $P_*$ is given on the whole closed square, but we need
to keep its values only on $\partial S$. To construct $P$ in the
interior, we first divide $S$ into smaller squares and then divide
each of these into triangles. We call the resulting triangulation
the \emph{mesh} and the corners of its triangles the \emph{mesh
vertices}. These include the centres of the smaller squares as well
as their corners; see Figure~\ref{fig:triangulation}.

At each vertex $z$ we choose a single value $p(z)\in\R^2$ close to $P_*(z)$,
shared by all triangles meeting at $z$. The three values at the
vertices of a triangle $T$ determine a unique affine map on $T$.
We want to choose them so that its derivative $B_T$ satisfies
\begin{equation}\label{eq:singular}
 cL\abs{\xi}\le\abs{B_T\xi}\le CL\abs{\xi}
 \qquad(\xi\in\R^2).
\end{equation}
These inequalities concern individual triangles. For example, when
$P_*$ is constant, Lemma~\ref{lem:cancel} applied after subtracting
the constant gives $\int_S JP=0$. Since \eqref{eq:singular} forces
$\abs{JP}\ge c^2 L^2$ a.e., both orientations must in fact occur.

We construct the mesh in Section~\ref{sec:mesh}, choose the vertex
values in Section~\ref{sec:vertices} and verify the estimates for
$P$ in Lemma~\ref{lem:map}. Section~\ref{sec:local} then uses
\eqref{eq:singular} to solve for $V$ and prove \eqref{eq:local}.

\subsection{The mesh and the distance to the boundary}\label{sec:mesh}

Why do we need squares of different sizes? Suppose that $P_*$
is constant on $\partial S$. If a triangle had a whole edge on
$\partial S$, the affine map on that triangle would be constant
along the edge, contradicting the lower bound in \eqref{eq:singular}.
We therefore keep every closed triangle inside $S$ and let the
triangles shrink as we approach $\partial S$.

On a triangle of diameter $r$, the values of $P_*$ at the vertices
differ by at most $Lr$. We want room to perturb them on this same
scale while making the perturbations tend to zero at the boundary.
We therefore take $r$ comparable to the distance to $\partial S$.
Lemma~\ref{lem:subsq} first gives this comparison for squares.
It also shows that touching
squares differ in side length by at most a factor of two, which
will let us match the triangles along their common sides.
We obtain the \emph{dyadic subsquares} of $S$ by repeatedly
dividing a square into four equal squares, its \emph{children}.
The square being divided is their \emph{parent}. The depth of a square
is the number of subdivisions from $S$, which has depth zero.
A square and its successive parents are its ancestors; the reverse
relation defines descendants. Figure~\ref{fig:subsquares} shows the
first three levels of the family selected below.

\begin{lemma}[Maximal dyadic subsquares]\label{lem:subsq}
Let $S$ be an open square and $d(x)=\dist(x,\partial S)$. Let
$\mathcal W(S)$ consist of the dyadic subsquares $D$ of $S$ maximal
under inclusion subject to $\overline{3D}\subset S$, where $3D$ is
the concentric triple. Write $\ell(D)$ for the side length of $D$.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item The closures $\overline D$, $D\in\mathcal W(S)$, form a
countable, locally finite cover of $S$ with pairwise disjoint interiors.
Here local finiteness means that every compact subset of $S$
meets only finitely many of these closed squares.
\item For every $D\in\mathcal W(S)$ and $x\in\overline D$,
\begin{equation}\label{eq:distance}
 \ell(D)<d(x)\le 4\ell(D).
\end{equation}
\item If $D,D'\in\mathcal W(S)$ and
$\overline D\cap\overline{D'}\ne\varnothing$, then
$\tfrac12\ell(D)\le\ell(D')\le2\ell(D)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Use coordinates parallel to the sides of $S$, so $d(x)$ is the least
of the four distances to its supporting lines. Given $x\in S$, choose
a dyadic subsquare $Q$ with $x\in\overline Q$ and $2\ell(Q)<d(x)$.
The closed triple of $Q$ extends at most $2\ell(Q)$ from $x$ in
each coordinate, so it lies in $S$. Ascending the finite chain from
$Q$ to $S$ gives a largest admissible ancestor, possibly $Q$ itself.
The dyadic grid is countable, and two squares with intersecting
interiors are nested. This proves coverage and disjointness.

Fix $D\in\mathcal W(S)$ and put $\ell=\ell(D)$. Since the closed
triple extends by $\ell$ beyond each side of $D$ and lies in the
open square $S$, in fact $d(x)>\ell$ on $\overline D$. By maximality
the closed triple of the parent meets a supporting line of $S$.
The parent's centre is at most $3\ell$ from this line, and every
point of $\overline D$ is within $\ell$ of that centre in the normal
direction. This proves the upper bound in \eqref{eq:distance}.

At any common point of the two closures we obtain
$\ell(D')<d(x)\le4\ell(D)$. Since the ratio of side lengths is a
power of two, $\ell(D')\le2\ell(D)$. Interchange $D$ and $D'$ for
the reverse bound. Finally, if $\overline D$ meets a nonempty compact
$K\subset S$, then $\ell(D)\ge\min_K d/4>0$. Only finitely many
such squares fit in $S$ with disjoint interiors.
\end{proof}

\begin{figure}[p]
\centering
\definecolor{clay}{HTML}{B54C1B}
\definecolor{sand}{HTML}{FBE5D4}
\definecolor{lagoon}{HTML}{9CDED3}
\begin{minipage}{\linewidth}
\refstepcounter{figure}\label{fig:subsquares}
{\large\bfseries\color{ink}Figure \thefigure.\enspace
Maximal dyadic squares \hfill {\normalsize Lemma~\ref{lem:subsq}}}\par
\smallskip
Take $S=(0,8\ell)^2$ and $D=(5\ell,6\ell)\times(3\ell,4\ell)$.
Write $\widehat D$ for its dyadic parent. The points $z$ and $m$ mark
the top left corner and the midpoint of the right side of $D$.
\par\medskip
\centering
\begin{tikzpicture}[x=.79cm,y=.79cm,font=\small,line join=round,
  tag/.style={font=\small\sffamily\bfseries,ink,anchor=west,inner sep=0pt}]
 \node[tag] at (0,8.52) {\textcolor{sea}{A}\quad Three levels of $\mathcal W(S)$};
 \node[tag] at (9.94,8.52) {\textcolor{sea}{B}\quad Why the parent fails};
 \foreach \h/\last/\inner/\tint in {1/5/3/lagoon!70,.5/13/11/pale,.25/29/27/ink!5}{
   \begin{scope}[x={.79*\h cm},y={.79*\h cm}]
     \pgfmathtruncatemacro{\stop}{\last+1}
     \pgfmathtruncatemacro{\far}{\last-1}
     \fill[\tint,even odd rule] (2,2) rectangle (\stop,\stop)
                                  (4,4) rectangle (\far,\far);
     \foreach \i in {2,...,\stop}{
       \draw[muted!75,line width=.27pt] (\i,2)--(\i,4) (\i,\far)--(\i,\stop)
                         (2,\i)--(4,\i) (\far,\i)--(\stop,\i);
     }
     \foreach \i in {2,3,4}{
       \draw[muted!75,line width=.27pt] (\i,2)--(\i,\stop) (2,\i)--(\stop,\i)
                ({\stop+2-\i},2)--({\stop+2-\i},\stop)
                (2,{\stop+2-\i})--(\stop,{\stop+2-\i});
     }
   \end{scope}
 }
 \draw[ink,thick] (0,0) rectangle (8,8);
 \fill[sea] (5,3) rectangle (6,4);
 \fill[sand] (6,3) rectangle (6.5,4);
 \draw[clay,semithick] (6,3) rectangle (6.5,4) (6,3.5)--(6.5,3.5);
 \node[white] at (5.48,3.5) {$D$};
 \draw[clay,semithick] (6,3.5)--(6.32,3.5)--(8.15,3.84)
       node[right,inner sep=1pt] {$m$};
 \filldraw[fill=clay,draw=white,line width=.6pt] (6,3.5) circle (2.1pt);
 \filldraw[fill=ink,draw=white,line width=.6pt] (5,4) circle (2.1pt);
 \node[ink] at (4.67,4.32) {$z$};
 \foreach \u/\shade/\lab in {.62/lagoon!70/\ell,3.25/pale/{\ell/2},5.92/ink!5/{\ell/4}}{
   \draw[fill=\shade,draw=muted!75,line width=.45pt] (\u,-.74) rectangle ++(.36,.36);
   \node[anchor=west,ink] at ({\u+.43},-.56) {$\lab$};
 }
 \begin{scope}[shift={(9.94,0)}]
  \fill[sand!52] (2,0) rectangle (8,6);
  \fill[pale] (4,2) rectangle (7,5);
  \draw[ink,thick] (0,0) rectangle (8,8);
  \draw[clay,line width=1pt,dash pattern=on 4pt off 2pt]
                 (2,0)--(2,6)--(8,6);
  \draw[clay,line width=2pt] (2,0)--(8,0)--(8,6);
  \draw[sea,thick,densely dashed] (4,2) rectangle (7,5);
  \draw[ink!52,thin] (5,2)--(5,4) (4,3)--(6,3);
  \draw[ink,thick] (4,2) rectangle (6,4);
  \fill[sea] (5,3) rectangle (6,4);
  \node[white] at (5.5,3.5) {$D$};
  \node[ink] at (4.5,2.52) {$\widehat D$};
  \node[sea] at (6.28,4.52) {$3D$};
  \node[clay] at (2.79,5.48) {$3\widehat D$};
  \node[ink] at (.52,7.44) {$S$};
  \draw[ink,thin,|<->|] (6,3.5)--(8,3.5);
  \node[above,ink,fill=white,inner sep=1.5pt] at (7,3.68) {$2\ell$};
  \node[clay,below right,inner sep=3pt] at (6,3.5) {$m$};
  \filldraw[clay,draw=white,line width=.6pt] (6,3.5) circle (2.1pt);
  \filldraw[ink,draw=white,line width=.6pt] (5,4) circle (2.1pt);
  \node[ink] at (4.66,4.34) {$z$};
  \draw[sea,thick,densely dashed] (.05,-.56)--(.8,-.56);
  \node[anchor=west,ink] at (.85,-.56) {$\overline{3D}\subset S$};
  \draw[clay,thick,dashed] (4.1,-.56)--(4.85,-.56);
  \node[anchor=west,ink] at (4.9,-.56) {$\overline{3\widehat D}\not\subset S$};
 \end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}[t]{.485\linewidth}\small\color{muted}
\textbf{A.} The white strip contains all finer levels.
The two small orange squares have side $\ell/2$.
Each meets half the right side of $D$.
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}\small\color{muted}
\textbf{B.} The closed triple of $D$ fits inside $S$.
The parent's triple touches $\partial S$ along the orange segments.
Here $2\ell=d(m)\le d(x)\le d(z)=3\ell$ for $x\in\overline D$.
\end{minipage}
\par\medskip
\begin{minipage}{\linewidth}\small
\textbf{\color{sea}Why only a midpoint?}\enspace
If $D'$ touches $D$ at $x$, then $\ell(D')<d(x)\le4\ell(D)$.
The largest power of two below $4$ is $2$. Interchanging $D$ and $D'$
leaves only the ratios $1/2,1,2$.
\end{minipage}
\end{minipage}

\par\vspace{5mm}
{\color{gridgray}\hrule height .45pt}
\par\vspace{4mm}
\begin{minipage}{\linewidth}
\refstepcounter{figure}\label{fig:triangulation}
{\large\bfseries\color{ink}Figure \thefigure.\enspace
From squares to triangles \hfill {\normalsize Lemma~\ref{lem:mesh}}}\par
\smallskip
Dyadic alignment puts every extra corner at the midpoint of a side.
Mark all corners first, then join each square's centre to the marks on its boundary.
\par\medskip
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line join=round,
  tag/.style={font=\small\sffamily\bfseries,ink,anchor=west,inner sep=0pt},
  centre/.style={circle,fill=ink,inner sep=1.6pt},
  corner/.style={circle,fill=white,draw=ink,line width=.7pt,inner sep=1.45pt}]
 \node[tag] at (0,5.98) {\textcolor{sea}{C}\quad One side, two full edges};
 \node[tag] at (7.85,5.98) {\textcolor{sea}{D}\quad Eight triangles at $z$};
 \begin{scope}[shift={(.12,.57)}]
  \fill[pale] (0,0) rectangle (4.4,4.4);
  \fill[lagoon] (0,0)--(2.2,2.2)--(0,4.4)--cycle;
  \fill[sand] (2.2,2.2)--(4.4,4.4)--(4.4,2.2)--cycle;
  \fill[clay!9] (4.4,2.2)--(5.5,3.3)--(4.4,4.4)--cycle;
  \draw[ink,semithick] (0,0) rectangle (4.4,4.4)
             (4.4,0) rectangle (6.6,4.4) (4.4,2.2)--(6.6,2.2);
  \draw[sea,semithick] (0,0)--(4.4,4.4) (0,4.4)--(4.4,0)
             (2.2,2.2)--(4.4,2.2);
  \foreach \b in {0,2.2}{
   \draw[muted,semithick] (4.4,\b)--++(2.2,2.2) (6.6,\b)--++(-2.2,2.2);
   \node[centre] at (5.5,{\b+1.1}) {};
  }
  \draw[clay,line width=1.5pt] (4.4,0)--(4.4,4.4);
  \draw[sea,thin] (2.02,2.02)--(1.84,2.2)--(2.02,2.38);
  \draw[clay,thin] (4.14,2.2)--(4.14,2.46)--(4.4,2.46);
  \foreach \pt in {(0,0),(0,4.4),(4.4,0),(4.4,4.4),(6.6,0),(6.6,2.2),(6.6,4.4)}
     \node[corner] at \pt {};
  \node[centre] at (2.2,2.2) {};
  \node[ink,below] at (2.2,1.98) {$c_D$};
  \node[ink] at (.78,2.2) {$T_1$};
  \node[clay] at (3.77,2.87) {$T_2$};
  \node[ink] at (2.2,3.82) {$D$};
  \node[centre] at (0,4.4) {};
  \node[above,ink] at (0,4.48) {$z$};
  \node[above,ink] at (4.4,4.48) {$a$};
  \node[below,ink] at (4.4,-.08) {$b$};
  \filldraw[clay,draw=white,line width=.6pt] (4.4,2.2) circle (2.4pt);
  \node[clay] at (4.0,1.94) {$m$};
  \draw[muted,thin,|<->|] (0,-.71)--(4.4,-.71)
    node[midway,fill=white,inner sep=2pt,text=ink] {$\ell$};
  \draw[muted,thin,|<->|] (4.4,-.71)--(6.6,-.71)
    node[midway,fill=white,inner sep=2pt,text=ink] {$\ell/2$};
 \end{scope}
 \begin{scope}[shift={(10.68,2.77)}]
  \draw[gridgray,semithick] (-2.2,-2.2) rectangle (2.2,2.2);
  \foreach \a in {0,90,180,270}{
   \begin{scope}[rotate=\a]
    \fill[lagoon] (0,0)--(2.2,0)--(1.1,1.1)--cycle;
    \fill[pale] (0,0)--(1.1,1.1)--(0,2.2)--cycle;
    \draw[gridgray,thin] (1.1,1.1)--(2.2,2.2);
    \draw[sea,semithick] (0,0)--(1.1,1.1) (2.2,0)--(0,0);
    \draw[ink,semithick] (2.2,0)--(1.1,1.1)--(0,2.2);
    \node[centre] at (1.1,1.1) {};
    \node[corner] at (2.2,0) {};
   \end{scope}
  }
  \draw[gridgray,thin] (1.1,1.1)--(2.2,1.1) (1.1,-1.1)--(2.2,-1.1);
  \foreach \y in {-1.1,1.1}
     \filldraw[clay,draw=white,line width=.6pt] (2.2,\y) circle (2.2pt);
  \node[ink] at (1.84,-1.42) {$D$};
  \node[clay,anchor=west] at (2.26,-1.1) {$m$};
  \node[ink,anchor=west] at (2.26,0) {$a$};
  \draw[sea,dashed,thin] (0,0) circle (.78);
  \draw[clay,line width=1.2pt] (0:.78) arc (0:45:.78);
  \node[ink] at (22.5:1.26) {$45^\circ$};
  \node[circle,fill=ink,inner sep=2pt,text=white] at (0,0) {$z$};
  \node[ink] at (0,-2.91) {$8\cdot 45^\circ=360^\circ$};
 \end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}[t]{.485\linewidth}\small\color{muted}
\textbf{C.} Drawing $c_Dm$ makes $am$ and $mb$ full edges on
both sides. The right angles of $T_1$ and $T_2$ are at $c_D$ and
$m$, respectively. Their diameters are $\ell$ and $\ell/\sqrt2$.
\end{minipage}\hfill
\begin{minipage}[t]{.485\linewidth}\small\color{muted}
\textbf{D.} Four squares meet at $z$. Each contributes two
$45^\circ$ angles. The dashed circle crosses eight triangles.
This is the maximum: every angle at a vertex is at least $45^\circ$.
\end{minipage}
\end{minipage}
\end{figure}

We now turn the squares into triangles. In panel~C of
Figure~\ref{fig:triangulation}, two smaller squares share the two
halves of the side $ab$ of $D$. Their common corner $m$ is the
midpoint of $ab$. If we left $ab$ as a single edge in $D$,
affine interpolation would force
$p(m)=(p(a)+p(b))/2$. On the other side, however, $m$ is a corner
where we want to perturb the value of $P_*$ just as at any other
vertex. Joining $c_D$, the centre of $D$, to $m$ gives both sides
the same two edges $am$ and $mb$. On each edge the affine traces
then agree because they have the same endpoint values.

Accordingly, on each $D\in\mathcal W(S)$ mark its four corners and
every corner of a touching square that lies on $\partial D$. Join
the centre $c_D$ to all the marked points. Let $\T$ be the family
of open triangles so obtained and write $r_T=\operatorname{diam}T$.
The vertex set $\mathcal V$ consists of all the centres $c_D$ and
all the marked points, with a shared point counted only once.
Two vertices are \emph{neighbours} if they are the endpoints of
an edge of a triangle in $\T$.

Lemma~\ref{lem:mesh} shows that the triangles fit together along
full edges and retain the distance estimate of Lemma~\ref{lem:subsq}.
Having full common edges will also let us prescribe a single flux
on each edge in Section~\ref{sec:local}. The bound of eight on the
number of neighbours and on the number of triangles meeting at a
vertex will be used to choose $p(z)$ in Section~\ref{sec:vertices}.

\begin{lemma}[Properties of the triangulation]\label{lem:mesh}
The family $\T$ has the following properties.
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item The closures $\overline T$ form a countable, locally finite
cover of $S$. Two distinct closed triangles are disjoint or meet
in a common vertex or a full common edge.
\item Every $T\in\T$ is right isosceles. If $T$ comes from $D$, then
$r_T\in\{\ell(D),\ell(D)/\sqrt2\}$ and
\begin{equation}\label{eq:whitney}
 d(x)\asymp r_T\quad(x\in\overline T),\qquad
 |T|=\tfrac14 r_T^2,\qquad
 r_T/\sqrt2\le |e|\le r_T\quad(e\text{ an edge of }T).
\end{equation}
\item Each closed edge lies in $S$ and is a full side of exactly two
triangles. The triangles meeting at a vertex form a cyclic fan:
in their circular order around the vertex, each shares an edge
with the next, including the last with the first. At most eight
triangles meet at any vertex, and each vertex has at most eight
neighbours.
\end{enumerate}
\end{lemma}
\begin{proof}
Fix $D$ and put $\ell=\ell(D)$. By Lemma~\ref{lem:subsq} and dyadic
alignment, all marks on a side lie on the grid of spacing $\ell/2$.
Thus the only possible extra mark is the midpoint. Each square
contributes at most eight triangles whose closures fill $\overline D$.
Countability and local finiteness follow from Lemma~\ref{lem:subsq}.
On a shared segment both squares mark its endpoints and exactly the
same intervening corners. Their subdivisions therefore agree. A
point contact is also marked on both sides. Together with the fan
construction inside each square this proves the intersection claim.

An undivided side and the centre form a right isosceles triangle
with hypotenuse $\ell$. Joining the centre to the midpoint bisects
it into two right isosceles triangles with legs $\ell/2$. This gives
the stated diameters, areas and edge lengths. The distance comparison
follows from \eqref{eq:distance} since $\overline T\subset\overline D$.

Every $\overline T$ lies strictly inside $S$. By local finiteness,
a sufficiently small disk about an interior point of an edge meets
only triangles whose closures contain that point. Coverage and
disjoint interiors force one triangle on each side. Likewise a small
circle about a vertex is partitioned into arcs by its incident
triangles, one arc between consecutive edges. Each arc subtends at
least $\pi/4$, so there are at most eight arcs and as many edges.
\end{proof}

\subsection{Choosing the vertex values}\label{sec:vertices}

We now choose $p(z)\in\R^2$ for each $z\in\mathcal V$, one vertex
at a time. We keep the images of neighbouring vertices apart and,
when we reach the last vertex of a triangle, keep its image away
from the line through the other two images. This gives the image
triangle both a sufficiently long base and a sufficiently large
altitude.

\step{Order and candidates}
Fix any enumeration of $\mathcal V$. For example, list the squares
by increasing dyadic depth, breaking ties by the coordinates of the
centre, and list the vertices of each square's triangulation in
lexicographic order, skipping repetitions. There are finitely many
squares at each depth. Set
\[
 \delta=\frac1{40},\qquad \rho_z=Ld(z),\qquad
 G=\left\{(i/10,j/10):i,j\in\{-5,-4,\ldots,5\}\right\}.
\]
Order $G$ by putting $(0,0),(1/10,0),(0,1/10)$ first, followed by
the remaining points in lexicographic order. At vertex $z$ test the
$121$ candidates
\[
                     y=P_*(z)+\rho_z g,\qquad g\in G,
\]
in this order. They all lie in $B(P_*(z),\rho_z)$.

\begin{samepage}
\step{The rule}
Set $p(z)$ equal to the \emph{first} candidate $y$ passing both tests:
\begin{enumerate}
\setlength{\itemsep}{1pt}
\item $\abs{y-p(z')}>\delta\rho_z$ for every earlier neighbour $z'$;
\item $\dist(y,\operatorname{line}(p(z'),p(z'')))>\delta\rho_z$
whenever $z,z',z''$ are the vertices of a triangle and both $z',z''$
are earlier than $z$.
\end{enumerate}
\end{samepage}
Here $\operatorname{line}(a,b)$ denotes the full straight line through
$a,b$. The earlier pair are neighbours, so the first test has already
made their images distinct. An empty list of tests imposes no
restriction. Once assigned, $p(z)$ is never changed. In Figure~\ref{fig:rule},
the first test excludes a closed disk around each earlier neighbour's image,
and the second excludes a closed strip about the line through $p(b)$
and $p(c)$, where $b,c$ are the two earlier vertices of the shaded
triangle.

\step{Why a candidate always passes}
The grid spacing is $\rho_z/10$. Each forbidden disk has diameter
$\rho_z/20$, so excludes at most one candidate. A forbidden strip
has width $\rho_z/20$. One component of its unit normal has absolute
value at least $1/\sqrt2$. On each of the eleven grid lines parallel
to that coordinate axis, successive candidates differ in normal
projection by at least $\rho_z/(10\sqrt2)>\rho_z/20$. Thus the strip
excludes at most eleven points. By Lemma~\ref{lem:mesh} at most
$8+8\cdot11=96<121$ candidates fail. This proves by induction that
$p$ is defined on all vertices. Only $S,L,P_*$ and the fixed orders
enter this rule.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\definecolor{clay}{HTML}{B54C1B}
\definecolor{sand}{HTML}{FBE5D4}
\refstepcounter{figure}\label{fig:rule}
{\large\bfseries\color{ink}Figure \thefigure.\enspace
Choosing $p(z)$ \hfill {\normalsize Section~\ref{sec:vertices}}}\par
\smallskip
Only $a,b,c$ precede $z$ in this fan. In B and C the origin is $P_*(z)$
and the unit is $\rho_z/10$. Each forbidden disk has radius $1/4$;
the forbidden strip has width $1/2$. In C, $y_1,y_2,y_3$ denote the
first three candidates in the order tested.
\par\medskip
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,line join=round,
  tag/.style={font=\small\sffamily\bfseries,ink,anchor=west,inner sep=0pt},
  fixed/.style={circle,fill=ink,draw=white,line width=.55pt,inner sep=2pt},
  later/.style={circle,fill=white,draw=muted,line width=.65pt,inner sep=1.55pt}]
 \node[tag] at (0,4.52) {\textcolor{sea}{A}\quad Earlier neighbours};
 \node[tag] at (4.93,4.52) {\textcolor{sea}{B}\quad All $121$ candidates};
 \node[tag] at (9.98,4.52) {\textcolor{sea}{C}\quad The first three trials};
 \begin{scope}[shift={(2.1,2.1)},x=1.78cm,y=1.78cm]
   \draw[gridgray!70,thin] (-1,-1) rectangle (1,1);
   \fill[pale] (0,0)--(0,-1)--(.5,-.5)--cycle;
   \foreach \ang in {0,90,180,270}{
     \begin{scope}[rotate=\ang]
       \draw[gridgray,thin] (.5,.5)--(1,1);
       \draw[muted,thin] (0,0)--(1,0)--(.5,.5)--(0,0) (.5,.5)--(0,1);
     \end{scope}
   }
   \draw[ink,thick] (-1,0)--(0,0)--(0,-1)--(.5,-.5)--(0,0);
   \draw[clay,line width=1.2pt] (0,-1)--(.5,-.5);
   \foreach \pt in {(1,0),(.5,.5),(0,1),(-.5,.5),(-.5,-.5)}
     \node[later] at \pt {};
   \node[fixed] at (-1,0) {};
   \node[fixed] at (0,-1) {};
   \node[fixed] at (.5,-.5) {};
   \node[ink] at (-.705,.127) {$a$};
   \node[ink] at (-.136,-.69) {$b$};
   \node[ink] at (.72,-.493) {$c$};
   \node[circle,fill=sea,text=white,inner sep=2.1pt] at (0,0) {$z$};
 \end{scope}
 \begin{scope}[shift={(7.06,2.105)},x=.35cm,y=.35cm]
   \fill[sand] (.75,-5.5) rectangle (1.25,5.5);
   \draw[clay,thin] (.75,-5.5)--(.75,5.5) (1.25,-5.5)--(1.25,5.5);
   \draw[clay,dashed,thin] (1,-5.5)--(1,5.5);
   \foreach \i in {-5,...,5}{
     \foreach \j in {-5,...,5}
       \fill[muted!85] (\i,\j) circle (1.22pt);
     \fill[clay] (1,\i) circle (1.38pt);
   }
   \foreach \pt in {(0,0),(1,-2.5),(1,-1.5)}{
     \filldraw[draw=ink,fill=ink!20,semithick] \pt circle[radius=.25];
     \fill[ink] \pt circle (1.18pt);
   }
   \draw[sea,thick,dashed] (-2.5,-3.35) rectangle (3.5,1.45);
   \filldraw[fill=sea,draw=white,line width=.35pt] (0,1) circle (2.45pt);
   \draw[gridgray,thin] (-5.5,-5.5) rectangle (5.5,5.5);
 \end{scope}
 \begin{scope}[shift={(11.995,2.875)},x=.802cm,y=.802cm]
   \fill[sand] (.75,-3.35) rectangle (1.25,1.45);
   \draw[clay,semithick] (.75,-3.35)--(.75,1.45) (1.25,-3.35)--(1.25,1.45);
   \draw[clay,dashed,semithick] (1,-3.35)--(1,1.45);
   \draw[clay,line width=1.2pt] (1,-2.5)--(1,-1.5);
   \foreach \i in {-2,...,3}
     \foreach \j in {-3,...,1}
       \fill[muted!85] (\i,\j) circle (1.38pt);
   \foreach \pt in {(0,0),(1,-1.5),(1,-2.5)}
     \filldraw[draw=ink,fill=ink!14,semithick] \pt circle[radius=.25];
   \foreach \yy/\vname in {-2.5/b,-1.5/c}{
     \fill[ink] (1,\yy) circle (1.9pt);
     \node[ink,anchor=west,inner sep=0pt] at (1.48,\yy) {$p(\vname)$};
   }
   \foreach \i in {0,1}{
     \draw[clay,line width=1.45pt,line cap=round]
       (\i,0) ++(-.09,-.09)--++(.18,.18)
       (\i,0) ++(-.09,.09)--++(.18,-.18);
   }
   \node[ink] at (-.55,-.42) {$y_1$};
   \node[clay] at (1.6,-.38) {$y_2$};
   \draw[sea,thick] (0,1) circle (4.1pt);
   \fill[sea] (0,1) circle (2.4pt);
   \node[sea] at (-.55,.68) {$y_3$};
   \draw[sea,thick,dashed] (-2.5,-3.35) rectangle (3.5,1.45);
 \end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}[t]{.303\linewidth}\small\color{muted}
\textbf{A.} The three earlier neighbours give three disks. Only $zbc$ is
a triangle with both other vertices already assigned.
\end{minipage}\hfill
\begin{minipage}[t]{.313\linewidth}\small\color{muted}
\textbf{B.} Take $p(a)=(0,0)$,
$p(b)=(1,-5/2)$ and $p(c)=(1,-3/2)$.
The line through $p(b),p(c)$ gives a strip excluding $11$ points.
\end{minipage}\hfill
\begin{minipage}[t]{.34\linewidth}\small\color{muted}
\textbf{C.} $y_1=p(a)$ fails test~1.
$y_2=(1,0)$ misses the disks but lies on the line beyond $p(c)$.
The first point to pass
both tests is $y_3=(0,1)$.
\end{minipage}
\end{minipage}
\par\medskip

\subsection{The map on the whole square}\label{sec:interpolate}

For $T\in\T$ write $z_1,z_2,z_3$ for its vertices and $p_i=p(z_i)$.
Each $p_i$ is a vector in $\R^2$: its index labels a vertex, whereas
$P_1,P_2$ denote the two scalar components of $P$.
For $x\in\overline T$ let $\mu_i^T(x)$ be its barycentric coordinates:
these are the unique nonnegative numbers with
$\sum_i\mu_i^T(x)=1$ and $\sum_i\mu_i^T(x)z_i=x$. Define
\begin{equation}\label{eq:defP}
 \boxed{\displaystyle
 P(x)=
 \begin{cases}
  \mu_1^T(x)p_1+\mu_2^T(x)p_2+\mu_3^T(x)p_3,
     &x\in\overline T,\quad T\in\T,\\[2pt]
  P_*(x),&x\in\partial S .
 \end{cases}}
\end{equation}
In the first line take \emph{any} closed triangle containing $x$.
In particular $P(z)=p(z)$ at a vertex. There is no mesh vertex on
$\partial S$, so the second line is a separate prescription.

\step{Example with zero boundary data}
Take $P_*\equiv0$ and choose an enumeration beginning with the
three vertices of one triangle, in the order $z_1,z_2,z_3$. The
first vertex takes $0$, the second must avoid $0$, and the third
must avoid the horizontal line through the first two images.
The rule gives
\[
 p_1=(0,0),\qquad p_2=(\rho_{z_2}/10,0),\qquad
 p_3=(0,\rho_{z_3}/10).
\]
Thus on this triangle
$P(x)=(\rho_{z_2}\mu_2^T(x),\rho_{z_3}\mu_3^T(x))/10$.
The two coordinates vary independently even though the old map is
constant. Later choices on neighbouring triangles cannot change them.

\begin{lemma}[The piecewise affine map $P$]\label{lem:map}
For the data of Lemma~\ref{lem:local}, the rule \eqref{eq:defP}
defines a unique continuous map on $\overline S$ once the vertex
values have been fixed. It is affine on each triangle and satisfies
\[
 \abs{P(x)-P_*(x)}\le CLd(x)\quad(x\in\overline S),\qquad
 \Lip(P)+\norm{DP}_{L^\infty(S)}\le CL .
\]
On each $T$ its derivative $B_T$ satisfies \eqref{eq:singular}.
All constants are absolute. No choice depends on $h$.
\end{lemma}
\begin{proof}
\step{Agreement on edges}
If $x=(1-t)z_i+tz_j$ with $0\le t\le1$, the opposite barycentric
coordinate vanishes. Both triangles give
$P(x)=(1-t)p(z_i)+tp(z_j)$. By Lemma~\ref{lem:mesh}, these edges
and the vertices are the only possible overlaps. Local finiteness
gives continuity in $S$. Uniqueness among piecewise affine maps
with these values follows since three noncollinear vertices
determine an affine map.

\step{Derivative on a triangle}
Order the vertices of $T$ by the time they were assigned. Put
\[
 X_T=[\,z_2-z_1\ \ z_3-z_1\,],\qquad
 Y_T=[\,p_2-p_1\ \ p_3-p_1\,],
\]
where the displayed vectors are columns. Solving for
$(\mu_2^T,\mu_3^T)^{\mathsf T}=X_T^{-1}(x-z_1)$ in \eqref{eq:defP}
gives an equivalent formula and the derivative:
\begin{equation}\label{eq:affineP}
 P(x)=p_1+Y_TX_T^{-1}(x-z_1)\quad(x\in\overline T),\qquad
 B_T=DP|_T=Y_TX_T^{-1}.
\end{equation}
By \eqref{eq:whitney}, $d(z_i)\asymp r_T$ and
$\abs{\det X_T}=2\abs T=r_T^2/2$. Thus
$\abs{X_T^{-1}}\lesssim r_T^{-1}$. The candidate disks give
\[
 \abs{p_i-p_j}\le L\bigl(d(z_i)+\abs{z_i-z_j}+d(z_j)\bigr)
 \lesssim Lr_T ,
\]
so $\abs{Y_T}\lesssim Lr_T$ and $\abs{B_T}\lesssim L$.

The first test at $z_2$ gives $\abs{p_2-p_1}>\delta Ld(z_2)$.
The second test at $z_3$ gives the altitude over this base. Hence
\[
 \abs{\det Y_T}
 =\abs{p_2-p_1}\dist(p_3,\operatorname{line}(p_1,p_2))
 \ge \delta^2 L^2 d(z_2)d(z_3)\gtrsim L^2r_T^2 .
\]
It follows that $\abs{\det B_T}\gtrsim L^2$. The product of the
two singular values is $\abs{\det B_T}$ and the larger is at most
$CL$, proving \eqref{eq:singular}.

\step{Boundary values and the global bound}
For $x\in\overline T$, use $\sum_i\mu_i^T(x)=1$ to get
\[
 \abs{P(x)-P_*(x)}
 \le L\sum_{i=1}^3\mu_i^T(x)\bigl(d(z_i)+\abs{z_i-x}\bigr)
 \le CLd(x)
\]
by \eqref{eq:whitney}. Thus the interior values converge to $P_*(a)$
as $x\to a\in\partial S$, as required by the second line of
\eqref{eq:defP}. Every segment between two interior points is compact
in $S$ and meets finitely many closed triangles. Adding the affine
bounds along its pieces gives $\Lip(P|_S)\le CL$. Continuity extends
the same estimate to $\overline S$. The weak derivative agrees with
$B_T$ on each open triangle, and the countably many edges have area
zero. This gives the gradient bound and proves \eqref{eq:trace}.
\end{proof}

\section{Solving for the second pair of coordinates}\label{sec:local}

Fix $h\in L^4_0(S)$ and take $P$ as constructed in
Section~\ref{sec:geometry}. We now complete Lemma~\ref{lem:local}
by solving $\B(P,V)=h$ with $V$ vanishing on the boundary of $S$. The difficulty is that $h$ has mean zero
on the square but need not have mean zero on each triangle.
If we tried to solve separately on each triangle with $V$ zero
on all three sides, the divergence theorem would force the
integral of $\B(P,V)$ over that triangle to vanish.

We therefore build $V$ in two steps. First we write $\B(P,V)$ as
a divergence and choose $V$ along the shared edges so that the net
outward flux from each triangle equals the integral of $h$ over it.
The remaining error now has mean zero on each triangle. We can
correct it in the interior without changing the edge values.
The main estimate controls the cost of the first step as the
triangles become arbitrarily small near the boundary of $S$.

\subsection{The coefficient matrix and its normal trace}

For the map $P$ of Lemma~\ref{lem:map} set
\begin{equation}\label{eq:A}
 A=\begin{pmatrix}
 -\partial_2P_1 & \partial_1P_1\\
 -\partial_2P_2 & \partial_1P_2
 \end{pmatrix}
 =DP\begin{pmatrix}0&1\\-1&0\end{pmatrix}.
\end{equation}
Right multiplication by this orthogonal matrix preserves singular
values. Hence on each triangle $A_T=A|_T$ is constant with
$\abs{A_T}\le CL$ and $\abs{A_T^{-1}}\le C/L$. For matrices put
$A:B=\sum_{ij}A_{ij}B_{ij}$. Direct expansion gives
\begin{equation}\label{eq:flux}
 \B(P,V)=A:DV=\diver(A^{\mathsf T}V).
\end{equation}
For the second identity, every row of $A$ has distributional divergence
$-\partial_1\partial_2 P_i+\partial_2\partial_1 P_i=0$. Apply the
product rule with smooth $V$ and then approximate locally in $W^{1,4}$.
The field $A$ is bounded, so the products converge in $L^4_{\rm loc}$.

By Lemma~\ref{lem:mesh}, each edge $e$ has exactly two adjacent
triangles. Choose one unit normal $n_e$ for both.
With $\tau_e=((n_e)_2,-(n_e)_1)$,
\begin{equation}\label{eq:qe}
 q_e:=A_T n_e=DP|_T\,\tau_e=\partial_{\tau_e}(P|_e),
 \qquad cL\le\abs{q_e}\le CL .
\end{equation}
The derivative in the middle is that of the common affine edge trace.
Thus the vector $q_e$ is independent of the side used to compute it.

\step{Why a direct inversion fails}
Take $w\in W^{1,4}_0(S;\R^2)$ with $\diver w=h$ as in
\eqref{eq:bog}. One might set $V=(A_T^{\mathsf T})^{-1}w$ on each
triangle. This gives the desired divergence inside every triangle
but the two traces of $V$ across an edge need not agree. Instead we
first prescribe just one number on each edge, the integral of the
normal flux. The remaining error will then have zero mean on every
triangle, which is exactly what a zero-trace solver needs.

\subsection{An edge correction with the right flux}

Fix an edge $e$ and denote its two adjacent triangles by $T^+$ and
$T^-$. On each of them let $\mu_1,\mu_2$ be the barycentric
coordinates corresponding to the endpoints $z_1,z_2$ of $e$. Define
$b_e=6\mu_1\mu_2$ on these triangles and zero elsewhere. It is
continuous: on each outer edge at least one factor vanishes, and
on $e$ the two traces are the same polynomial. In particular
$b_e$ has compact support in $S$ and belongs to $W^{1,4}_0(S)$.
Parametrizing the edge by $(1-t)z_1+tz_2$ gives
\[
 b_e|_e=6t(1-t),\qquad \av{b_e}{e}=\int_0^1 6t(1-t)\,dt=1.
\]

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
  \coordinate (a) at (.55,0);
  \coordinate (b) at (4.05,0);
  \coordinate (c) at (2.3,1.75);
  \coordinate (d) at (2.3,-1.75);
  \fill[pale] (a)--(b)--(c)--cycle;
  \fill[ink!6] (a)--(d)--(b)--cycle;
  \draw[ink,semithick] (a)--(c)--(b)--(d)--cycle;
  \draw[sea,very thick] (a)--(b);
  \foreach \pt in {a,b,c,d}{\fill[ink] (\pt) circle(1.35pt);}
  \node[left] at (a) {$z_1$};
  \node[right] at (b) {$z_2$};
  \node[ink] at (1.97,.65) {$T^+$};
  \node[ink] at (2.3,-.84) {$T^-$};
  \node[below,sea] at (1.67,0) {$e$};
  \draw[->,ink,thick] (2.57,0)--(2.57,.69) node[right] {$n_e$};
  \draw[->,ink,thick] (2.57,0)--(3.42,0) node[midway,below] {$\tau_e$};
  \begin{scope}[shift={(6.5,-.83)}]
    \draw[->,muted] (0,0)--(4.3,0) node[right] {$t$};
    \draw[->,muted] (0,0)--(0,2.38) node[above] {$b_e|_e$};
    \draw[gridgray,dashed] (0,1.22)--(4,1.22);
    \node[left,muted] at (0,1.22) {$1$};
    \draw[sea,very thick,domain=0:1,samples=60,smooth,variable=\t]
      plot ({4*\t},{7.32*\t*(1-\t)});
    \node[below] at (0,0) {$0$};
    \node[below] at (4,0) {$1$};
    \node[sea,above] at (2,1.85) {$6t(1-t)$};
  \end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.91\linewidth}
\refstepcounter{figure}\small\color{muted}\textbf{Figure \thefigure.} The two triangles supporting $b_e$
and its trace on the common edge. The dashed line is the mean of the
trace. The same normal $n_e$ is used on both sides before inserting
the outward sign for a triangle.
\end{minipage}
\end{center}

The two traces of $w$ on $e$ agree. Indeed, approximate $w$ in
$W^{1,4}(S)$ by smooth compactly supported fields and restrict to the
two triangles. The approximating traces agree, and continuity of
each triangle's trace operator gives the same limit in $L^4(e)$.
Define
\begin{equation}\label{eq:bubble}
 v_e=\frac{\av{w\cdot n_e}{e}}{\abs{q_e}^2}\,q_e,\qquad
 V_{\rm edge}=\sum_e b_ev_e .
\end{equation}
Replacing $n_e$ by $-n_e$ changes the sign of both
$\av{w\cdot n_e}{e}$ and $q_e$, so $v_e$ is unchanged. For now the
sum is interpreted locally: on each triangle only its three edges
contribute, and on the interior of a given edge only its own term
can have nonzero trace.

Taking the scalar product with $q_e$ shows
\[
 \int_e V_{\rm edge}\cdot q_e\ds
 =\abs e\,\av{b_e}{e}\,v_e\cdot q_e
 =\abs e\,\av{w\cdot n_e}{e}
 =\int_e w\cdot n_e\ds .
\]
For the outward unit normal $n_T$ of a triangle, $n_T|_e=\pm n_e$.
Multiplication by this same sign on both sides and summation over
the three edges give
\begin{equation}\label{eq:means}
 \int_T A_T:DV_{\rm edge}\dx
 =\int_{\partial T} V_{\rm edge}\cdot A_T n_T\ds
 =\int_{\partial T} w\cdot n_T\ds
 =\int_T h\dx .
\end{equation}
The divergence formula for $w$ on $T$ follows from the trace theorem
and smooth approximation. The locality of the construction makes
\eqref{eq:means} valid before proving global summability.

\subsection{The cost of all edges, including those near the boundary}

On a fixed reference triangle $\widehat T$ and an edge $\widehat e$,
the $W^{1,4}$ trace estimate reads
\[
 \int_{\widehat e}\abs{\widehat w}^4\ds
 \le C\left(\int_{\widehat T}\abs{\widehat w}^4\dx+
             \int_{\widehat T}\abs{D\widehat w}^4\dx\right).
\]
Pull back $w$ by an affine map $\widehat T\to T$. Edge length scales
as $r_T$, area as $r_T^2$, and each reference derivative contributes
a factor bounded by $Cr_T$. Dividing the edge integral by $\abs e$
leaves
\begin{equation}\label{eq:tracescale}
 \av{\abs w^4}{e}
 \lesssim r_T^{-2}\int_T\abs w^4\dx
             +r_T^2\int_T\abs{Dw}^4\dx .
\end{equation}
By Jensen's inequality, \eqref{eq:qe} and \eqref{eq:bubble},
\[
 \abs{v_e}^4
 =\frac{\abs{\av{w\cdot n_e}{e}}^4}{\abs{q_e}^4}
 \lesssim L^{-4}\av{\abs w^4}{e}.
\]
Each barycentric coordinate has gradient of size equal to the inverse
of the corresponding altitude. Thus $\abs{Db_e}\le C/r_T$ on $T$.
It follows that $\int_T\abs{D(b_e v_e)}^4\dx\le C r_T^{-2}\abs{v_e}^4$.
Using \eqref{eq:tracescale} and summing over the three edges,
\begin{equation}\label{eq:edgebound}
 \sum_{e\subset\partial T}\int_T\abs{D(b_e v_e)}^4\dx
 \lesssim L^{-4}\left(
   r_T^{-4}\int_T\abs w^4\dx+\int_T\abs{Dw}^4\dx\right).
\end{equation}

Sum first over triangles. The interiors are disjoint, and the singular
weight $r_T^{-4}$ is bounded on $T$ by $C d^{-4}$ by
\eqref{eq:whitney}. The boundary Hardy inequality \eqref{eq:hardy} and
\eqref{eq:bog} therefore give
\begin{align}
 \sum_e\norm{D(b_e v_e)}_{L^4(S)}^4
 &\lesssim L^{-4}\left(\int_S\frac{\abs w^4}{d^4}\dx
                              +\int_S\abs{Dw}^4\dx\right)
 \lesssim L^{-4}\norm h_{L^4(S)}^4 . \label{eq:edgeall}
\end{align}
The fourth powers alone would not ensure convergence of the series
in a Banach space. Here the overlap is bounded: at a.e. point only
three summands can be nonzero. For every finite family $H$ of edges,
\[
 \normb{\sum_{e\in H}D(b_e v_e)}_{L^4(S)}^4
 \le 3^3\sum_{e\in H}\norm{D(b_e v_e)}_{L^4(S)}^4.
\]
Use this inequality on tails and Poincar\'e's inequality on $S$.
The partial sums converge in $W^{1,4}_0(S;\R^2)$ to the locally
defined $V_{\rm edge}$ in \eqref{eq:bubble}. In particular
\begin{equation}\label{eq:V0}
 \norm{DV_{\rm edge}}_{L^4(S)}\le CL^{-1}\norm h_{L^4(S)} .
\end{equation}
This also proves the zero trace at $\partial S$, where infinitely
many triangles accumulate.

\subsection{Correction with zero trace on each triangle}

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:local}]
Put $g_T=h|_T-A_T:(DV_{\rm edge}|_T)$. By \eqref{eq:means} it has integral
zero on $T$, and by \eqref{eq:V0} and the uniform bound on $A$,
\begin{equation}\label{eq:resid}
 \sum_{T\in\T}\norm{g_T}_{L^4(T)}^4
 =\norm{h-A:DV_{\rm edge}}_{L^4(S)}^4
 \lesssim \norm h_{L^4(S)}^4+L^4\norm{DV_{\rm edge}}_{L^4(S)}^4
 \lesssim \norm h_{L^4(S)}^4.
\end{equation}
Solve $\diver w_T=g_T$ on $T$ by \eqref{eq:bog}. Now we can safely
invert the matrix on each piece: set $V_T=(A_T^{\mathsf T})^{-1}w_T$.
Its trace on every side is zero. Since $A_T$ is constant,
\[
 A_T:DV_T=\diver(A_T^{\mathsf T}V_T)=g_T,\qquad
 \norm{DV_T}_{L^4(T)}\le CL^{-1}\norm{g_T}_{L^4(T)}.
\]
After extension by zero the gradient supports are disjoint up to
null sets. The fourth power of the gradient norm of any finite
subsum is therefore the sum of the corresponding fourth powers.
Equation~\eqref{eq:resid} and Poincar\'e give convergence of
$V_{\rm cell}=\sum_T V_T$ in $W^{1,4}_0(S;\R^2)$ with
$\norm{DV_{\rm cell}}_{L^4(S)}\le CL^{-1}\norm h_{L^4(S)}$.

Finally $V=V_{\rm edge}+V_{\rm cell}$ has zero trace and, on each triangle,
$\B(P,V)=A_T:DV_{\rm edge}+g_T=h$. The union of the edges has measure zero.
The gradient bound follows by the triangle inequality. With the
divergence operators fixed, every operation from $h$ to $V$ is linear.
\end{proof}

\section{Organizing the datum by size}\label{sec:dyadic}

We now turn from one square to the whole plane. To use
Lemma~\ref{lem:local} repeatedly, we need to decide where to
change the maps and how large a correction to make each time.
The key constraint is that each change in the right-hand side
must have mean zero on every square where we make a correction.

Simply cutting off a high peak can change the integral over the
square containing it. Instead, we work with a finite approximation
to $f$ and replace it on selected dyadic squares by its average
on each square. When a child's average exceeds the threshold in
absolute value, we mark its \emph{parent}. We average over the
maximal marked squares: their own averages are within the threshold,
even when their children have large averages of opposite signs.

As we raise the threshold, we recover the approximation in stages.
Successive stages have the same integral on each square selected
at the earlier stage, giving the cancellation needed in
Section~\ref{sec:iteration}. We also use the atomic decomposition
to bound the sum of the selected areas weighted by their thresholds.
This sum will control the energy in Section~\ref{sec:energy}.

\subsection{Reduction to finite sums of atoms}\label{sec:finite-atoms}

Fix a decomposition $f=\sum_i c_i a_i$ as in Section~\ref{sec:atoms}
and let $I_i$ be a supporting square for $a_i$. Since $\norm{a_i}_1\le1$,
the partial sums $f_N=\sum_{i=1}^N c_i a_i$ satisfy
\begin{equation}\label{eq:atomic}
 \norm{f-f_N}_1\le\sum_{i>N}\abs{c_i}\longrightarrow0,\qquad
 \sum_{i=1}^{N}\abs{c_i}\le C_{\rm at}\norm f_{\HH(\R^2)}.
\end{equation}
We first work with an arbitrary finite list of atoms and coefficients,
writing temporarily
\begin{equation}\label{eq:finite}
 f=\sum_{i=1}^N c_i a_i,\qquad M=\sum_{i=1}^N\abs{c_i}>0.
\end{equation}
The squares $I_1,\ldots,I_N$ lie in a bounded set, $f$ is bounded
and $\int f=0$.
The case $M=0$ is solved by zero maps. All estimates will use the
cost $M$ of this list. We do not assert that a finite decomposition
of a given bounded function has cost comparable to its Hardy norm.
In Section~\ref{sec:limits} we apply the resulting estimate to the
particular partial sums in \eqref{eq:atomic}.

\subsection{A dyadic grid that respects cancellation}

Start with a square $Q$ containing all the supporting squares $I_i$.
We call $Q$ the \emph{root} of the dyadic grid $\D(Q)$, which consists
of $Q$ and all the squares obtained by successively bisecting it in
both coordinates. We use a half-open convention on grid boundaries.

To estimate the area on which we correct the maps, we need to know
where a dyadic average of $f$ exceeds a given threshold in absolute
value. Since this can happen at any depth, we introduce the dyadic maximal function
\[
 \M_Q f(x)=\sup_{\substack{D\in\D(Q)\\x\in D}}
        \abs{\av{f}{D}}\qquad(x\in Q).
\]
For each threshold $\lambda_k$ with $k\ge1$, the stopping rule in
Section~\ref{sec:stopping} selects disjoint parents, each with a child
$D$ such that $\abs{\av fD}>\lambda_k$. Since $D$ lies in
$\{\M_Q f>\lambda_k\}$ and occupies a quarter of its parent, the
total area selected is at most four times the measure of this set.
The thresholds grow geometrically, so at each $x$ the sum of those
below $\M_Q f(x)$ is at most a constant times $\M_Q f(x)$.
Integrating gives the weighted area bound in \eqref{eq:packing}
used in Section~\ref{sec:energy}.

We therefore seek a grid for which $\int_Q\M_Q f\dx\le CM$.
Taking the absolute value \emph{after} averaging preserves cancellation:
an atom supported in $D$ has average zero on $D$, whereas its modulus
need not.

\begin{lemma}[Choice of grid]\label{lem:grid}
There is a square $Q$ containing all the supporting squares $I_i$ in
\eqref{eq:finite} such that
\begin{equation}\label{eq:grid}
 \int_Q\M_Q f\dx\le C_{\rm grid} M .
\end{equation}
One may take $C_{\rm grid}=13$ with the above normalization of atoms.
\end{lemma}

\begin{proof}
Choose $H$ large enough that all $I_i$ lie inside $(-H/4,H/4)^2$.
Let the centre $y$ of $Q_y$ of side $H$ be uniform in
$(-H/4,H/4)^2$. Every such root contains every $I_i$. At a proper
dyadic scale $s=2^{-j}H$, $j\ge1$, the vertical grid lines have
coordinates $y_1-H/2+ms$, with $m$ integral in the appropriate range,
and similarly for horizontal lines. Since $H/2$ is an integer multiple
of $s$, the phase in each coordinate is uniform modulo $s$.

Fix an atom $a$ on a square $I$ of side $r$. Denote by $E_s^ya$ the
function of cell averages at scale $s$ on $Q_y$. We treat two scale
ranges separately.

\step{Fine scales, $s\le r$}
Every cell meeting the support of $a$ lies in $3I$, and every average
has modulus at most $r^{-2}$. The integral of the supremum over
\emph{all} these scales is at most $9r^2 r^{-2}=9$, for every $y$.

\step{Coarse scales, $s>r$}
The root average vanishes. At a proper scale the cell averages all
vanish unless a vertical or horizontal grid line cuts the interior of
$I$: otherwise one cell contains $I$ up to its boundary. The chance
of a cut is at most $r/s$ for each coordinate, hence at most $2r/s$
by the union bound. Irrespective of the grid,
\[
 \int_{Q_y}\abs{E_s^ya}\dx
 =\sum_{\ell(D)=s}\absb{\int_D a\dx}
 \le\int_{Q_y}\abs a\dx\le1.
\]
We can bound the supremum on these scales by a sum. Thus
\[
 \mathbb E_y\int_{Q_y}\M_{Q_y} a\dx
 \le 9+\sum_{\substack{s>r\\s<H}}2r/s\le 9+4 .
\]
In the last inequality, start with the smallest proper scale exceeding
$r$, if one exists, and double it successively. No independence across
scales or across atoms is needed. By subadditivity the expected integral
for $f$ is at most $13M$, so some centre gives \eqref{eq:grid}.
\end{proof}

\step{Why the grid is chosen}
If we fix the initial square $Q$ in advance, the bound
\eqref{eq:grid} need not hold uniformly over all atoms supported in $Q$.
Take $Q=(-1,1)^2$, $I_j=(-2^{-j},2^{-j})^2$ for $j\ge0$, and
\[
 a_n(x)=\abs{I_n}^{-1}\operatorname{sgn}(x_1)\mathbf 1_{I_n}(x),
 \qquad n\ge1.
\]
Each quadrant of $I_j$ for $0\le j<n$ is a cell of $\D(Q)$ on which
the integral of $a_n$ has modulus $1/4$. Thus
$\M_Qa_n\ge1/\abs{I_j}$ a.e. on $I_j$. The disjoint rings give
\[
 \int_Q\M_Qa_n\dx\ \ge\
 \sum_{j=0}^{n-1}\frac{\abs{I_j\setminus I_{j+1}}}{\abs{I_j}}
 =\frac{3n}{4},
\]
although the atomic cost of this representation is one. This example
concerns the maximal-function estimate, not the energy of a solution.

\subsection{Finite depth and the parent stopping rule}\label{sec:stopping}

For the list \eqref{eq:finite} fix one root $Q$ given by
Lemma~\ref{lem:grid}, with $C_{\rm grid}=13$, for all depths.
At depth $m\ge1$ let $g=g_m$
equal $\av fD$ on each terminal square $D$ of side $2^{-m}\ell(Q)$
and be zero outside $Q$. Then
\begin{equation}\label{eq:gm}
 \int_Qg\dx=0,\qquad
 \norm g_\infty\le\norm f_\infty,\qquad \M_Q g\le\M_Q f.
\end{equation}
Indeed, down to depth $m$ the integrals of $g$ and $f$ on a cell
are equal. Below that depth the averages of $g$ just repeat the
terminal values. For fixed $m$ only finitely many cells are needed.

Let $R\ge2$ be the ratio of successive thresholds. We fix its value in
Section~\ref{sec:energy} independently of $m,Q,M$ and $f$. Define
\begin{equation}\label{eq:levels}
 \lambda_k=R^k M/\abs Q\quad(k\ge0),\qquad
 \F_0=\{Q\},\qquad \Omega_0=Q,\qquad F_0=0 .
\end{equation}
For $k\ge1$ mark a square $S$ of depth less than $m$ if
\emph{some child} $D$ of $S$ satisfies $\abs{\av gD}>\lambda_k$.
Take $\F_k$ to consist of all inclusion-maximal marked squares.
Thus whenever both a parent and a descendant are marked, the
descendant is discarded. Put
\begin{equation}\label{eq:stopped}
 \Omega_k=\bigcup_{S\in\F_k} S,\qquad
 F_k(x)=
 \begin{cases}
  \av gS,&x\in S\text{ for }S\in\F_k,\\
  g(x),&x\notin\Omega_k .
 \end{cases}
\end{equation}
The index $k$ counts thresholds, not dyadic depths. A square may
occur at successive thresholds. For $k\ge0$ write $G_k=F_{k+1}-F_k$
for the change in the datum at stage $k$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \begin{scope}
  \fill[pale] (0,1.35) rectangle (2.7,2.7);
  \draw[ink,semithick] (0,0) rectangle (2.7,2.7);
  \draw[ink] (1.35,0)--(1.35,2.7) (0,1.35)--(2.7,1.35);
  \node[sea] at (.675,2.025) {$+12$};
  \node[sea] at (2.025,2.025) {$-12$};
  \node at (.675,.675) {$2$};
  \node at (2.025,.675) {$2$};
  \node[muted] at (1.35,-.42) {Child values of $g$};
 \end{scope}
 \draw[->,ink,semithick] (3.02,1.35)--(4.17,1.35);
 \begin{scope}[shift={(4.5,0)}]
  \fill[pale] (0,0) rectangle (2.7,2.7);
  \draw[sea,thick] (0,0) rectangle (2.7,2.7);
  \node[sea] at (1.35,1.35) {$1$};
  \node[muted] at (1.35,-.42) {$F_k$ at $\lambda_k=4$};
 \end{scope}
 \node[ink,font=\normalsize] at (8.10,1.35) {$+$};
 \begin{scope}[shift={(9,0)}]
  \draw[ink,semithick] (0,0) rectangle (2.7,2.7);
  \draw[ink] (1.35,0)--(1.35,2.7) (0,1.35)--(2.7,1.35);
  \node at (.675,2.025) {$+11$};
  \node at (2.025,2.025) {$-13$};
  \node at (.675,.675) {$1$};
  \node at (2.025,.675) {$1$};
  \node[muted] at (1.35,-.42) {Remainder $g-F_k$};
 \end{scope}
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.91\linewidth}
\refstepcounter{figure}\small\color{muted}\textbf{Figure \thefigure.} Assume no strict ancestor of the
pictured square is marked. Two children exceed the threshold in modulus.
The parent average is $(12-12+2+2)/4=1$. Replacing all four children
by this value leaves a remainder with mean zero on the parent.
The remainder equals $G_k$ there only if $F_{k+1}=g$ there.
\end{minipage}
\end{center}

\begin{lemma}[Size, cancellation and total area]\label{lem:stopping}
Choose $K\ge0$ so that $\lambda_{K+1}\ge\norm g_\infty$.
Then $F_{K+1}=g$, $\Omega_{K+1}=\varnothing$, and
$\Omega_{k+1}\subseteq\Omega_k$. For $0\le k\le K$ we have
\begin{equation}\label{eq:increments}
 \begin{gathered}
 \norm{F_k}_\infty\le\lambda_k,\qquad
 \norm{G_k}_\infty\le(R+1)\lambda_k,\\
 G_k=0\ \text{off }\Omega_k,\qquad
 \int_S G_k\dx=0\quad(S\in\F_k).
 \end{gathered}
\end{equation}
Moreover
\begin{equation}\label{eq:packing}
 \sum_{k=0}^K\lambda_k\abs{\Omega_k}
 \le M+\frac{4R}{R-1}\int_Q\M_Q f\dx\le105M.
\end{equation}
\end{lemma}

\begin{proof}
\step{Nesting and size}
No child average exceeds $\lambda_{K+1}$, so the final family is empty.
A square marked at $k+1$ is marked at $k$ whenever $k\ge1$. It is
therefore contained in some maximal marked square at $k$, possibly
itself. The case $k=0$ follows from the definition of $\Omega_0$.

For $k\ge1$ a maximal marked $S$ has $|\av gS|\le\lambda_k$:
otherwise its parent would be marked, whereas the root itself has
average zero. Off $\Omega_k$ a terminal square with a value exceeding
the threshold in modulus would mark its parent and thus would be
covered. This proves $\norm{F_k}_\infty\le\lambda_k$ also at the
final level; $F_0=0$ satisfies its bound directly. Subtraction gives
the stated estimate on $G_k$.

\step{Local cancellation}
Both functions in the difference agree with $g$ off $\Omega_k$.
On a square $S\in\F_k$, $\int_S F_k=\int_S g$, including the root
case $k=0$. Each replacement at level $k+1$ either lies entirely
inside $S$ or misses its interior, by nesting and disjointness.
In the first case replacing by an average preserves the integral.
Consequently $\int_S F_{k+1}=\int_S g$ as well.

\step{Total area with weights}
For each $S\in\F_k$, $k\ge1$, select a child $D$ which caused the mark.
It has area $\abs S/4$ and lies in $\{\M_Q f>\lambda_k\}$ up to
a null set by \eqref{eq:gm}. The chosen children at the same level
have pairwise disjoint interiors. Hence
\[
 \abs{\Omega_k}\le 4\abs{\{x\in Q:\M_Q f(x)>\lambda_k\}}.
\]
At each $x$, summing the geometric progression of thresholds strictly
below $t=\M_Q f(x)$ costs at most $tR/(R-1)$. Integrate this bound,
and add $\lambda_0\abs Q=M$. This proves the first inequality in
\eqref{eq:packing}; the second follows since $R/(R-1)\le2$ and
$1+8\cdot13=105$.
\end{proof}

\section{An exact correction at every threshold}\label{sec:iteration}

Section~\ref{sec:dyadic} gave us a sequence of right-hand sides,
starting at $F_0=0$ and ending at $F_{K+1}=g$. We now construct a
single pair of maps that we update at each step. Suppose the pair
already gives $F_k$. On each square selected at this threshold we
want to change the maps so that they give $F_{k+1}$, while leaving
them unchanged outside the selected squares.

The order of the two changes matters. First we replace $P$ inside
each square, keeping its boundary values. Even with $U$ held fixed,
this can change the sum of the two Jacobians. We therefore compute
how much is still missing \emph{after} replacing $P$. The change
caused by $P$ has integral zero on each square, just as
$F_{k+1}-F_k$ does. We can thus apply Lemma~\ref{lem:local} to
the remaining error and correct $U$ without changing its boundary
values.

\begin{proposition}[Finite-depth bound]\label{prop:finite}
Fix a list \eqref{eq:finite} and a root $Q$ containing its supporting
squares and satisfying \eqref{eq:grid} with $C_{\rm grid}=13$.
For every $g=g_m$ as in Section~\ref{sec:dyadic}, there are
$P,U\in W^{1,2}_0(Q;\R^2)$
whose extensions by zero satisfy
\begin{equation}\label{eq:finiteenergy}
 \B(P,U)=g,\qquad
 \int_{\R^2}\bigl(\abs{DP}^2+\abs{DU}^2\bigr)\dx\le C M .
\end{equation}
The constant is uniform in the depth, the size of the root square,
the number of atoms and their positions and sizes.
\end{proposition}

We prove the equation first and the estimate in Section~\ref{sec:energy}.
Let $C_0,C_1$ be the constants of Lemma~\ref{lem:local}, and assume
for now that $R\ge\max\{2,C_0^2\}$. All conclusions so far hold
for every such $R$.

\subsection{The inductive statement and the replacement of the first map}

Let $(P_k,U_k)$ denote the pair after stage $k$. The subscripts here
label stages, not scalar components as in \eqref{eq:reorder}.
Initialize $P_{-1}=U_{-1}=0$. At stage $k=0,\ldots,K$ the starting
identity is
\begin{equation}\label{eq:old}
 \B(P_{k-1},U_{k-1})=F_k .
\end{equation}
It holds for $k=0$ by definition. We maintain that $P_{k-1}$ is globally
Lipschitz and zero outside $Q$, and $U_{k-1}$ is the extension of a
member of $W^{1,4}_0(Q;\R^2)$. At the end of stage $k$ we require
\begin{equation}\label{eq:Lip}
 \Lip(P_k)\le C_0\sqrt{\lambda_k},\qquad
 \norm{DP_k}_\infty\le C_0\sqrt{\lambda_k},\qquad
 \B(P_k,U_k)=F_{k+1}.
\end{equation}

The old map has Lipschitz constant zero initially. For $k\ge1$ it
has Lipschitz constant and gradient norm bounded by
\[
 C_0\sqrt{\lambda_{k-1}}
 =\frac{C_0}{\sqrt R}\sqrt{\lambda_k}\le\sqrt{\lambda_k}.
\]
For each $S\in\F_k$, denote by $P_{k,S}$ the local map
\eqref{eq:defP} of Lemma~\ref{lem:map} with
$P_*=P_{k-1}|_{\overline S}$ and $L=\sqrt{\lambda_k}$.
Explicitly, the disk at a vertex $z$ of this mesh is centred at
$P_{k-1}(z)$ and has radius $\sqrt{\lambda_k}\dist(z,\partial S)$.
Define the new global map by
\[
 P_k(x)=
 \begin{cases}
 P_{k,S}(x),&x\in S,\quad S\in\F_k,\\
 P_{k-1}(x),&x\notin\Omega_k .
 \end{cases}
\]
In particular $P_0$ is obtained on $Q$ from the zero map.
The map $P$ in Proposition~\ref{prop:finite} will be $P_K$.
The new right-hand side is determined only after this replacement.

Where closed replacement squares meet, even along part of a side or
at a vertex, both maps agree with the old trace. The family $\F_k$
is finite, and a line segment can be partitioned into
finitely many subsegments inside the replacement squares or in their
complement. Along boundary subsegments the map equals the old map.
The triangle inequality on this partition proves the global Lipschitz
bound. The gradient estimate follows on each open piece, and all
boundaries together have area zero. In particular $P_k$ still has
zero trace on $\partial Q$. If $\F_k$ is empty, the map is unchanged.

\subsection{Determining the datum after the replacement}

Write $\Delta P_k=P_k-P_{k-1}$ for the increment.
On each $S\in\F_k$ this difference is
Lipschitz with zero trace, hence belongs to $W^{1,2}_0(S;\R^2)$.
On the complement of the replacement squares its gradient vanishes
almost everywhere. We have
\begin{equation}\label{eq:delta}
 \norm{D\Delta P_k}_\infty\le (C_0+1)\sqrt{\lambda_k}.
\end{equation}
By bilinearity and \eqref{eq:old}, the exact error with the old $U$
and the new $P$ is
\begin{align}
 h_k
 &:=F_{k+1}-\B(P_k,U_{k-1}) \notag\\
 &=F_{k+1}-F_k-\B(\Delta P_k,U_{k-1})
 =G_k-\B(\Delta P_k,U_{k-1}).\label{eq:error}
\end{align}
All three conditions for a local correction can now be checked:
\begin{enumerate}
\setlength{\itemsep}{2pt}
\item $h_k=0$ a.e. off $\Omega_k$, by \eqref{eq:increments} and
the support property of $D\Delta P_k$.
\item $h_k\in L^4$ since $G_k$ is bounded with bounded support and
$\abs{\B(\Delta P_k,U_{k-1})}\le\abs{D\Delta P_k}\abs{DU_{k-1}}$
by the rotation formula \eqref{eq:A} and Cauchy--Schwarz.
\item $\int_S h_k\dx=0$ for every $S\in\F_k$. The integral of $G_k$
vanishes by Lemma~\ref{lem:stopping}. For each of the two remaining
Jacobians, apply Lemma~\ref{lem:cancel} to the component of
$\Delta P_k$ with zero trace and the corresponding component of
$U_{k-1}$ restricted to $S$.
\end{enumerate}

\subsection{The second map and the exact equation}

With $P_k$ already fixed, \eqref{eq:local} gives
$V_{k,S}\in W^{1,4}_0(S;\R^2)$ with
\[
 \B(P_k,V_{k,S})=h_k|_S,\qquad
 \norm{DV_{k,S}}_{L^4(S)}
 \le C_1\lambda_k^{-1/2}\norm{h_k}_{L^4(S)} .
\]
Extend these maps by zero and put
\[
 V_k=\sum_{S\in\F_k} V_{k,S},\qquad U_k=U_{k-1}+V_k .
\]
The sum defining $V_k$ is finite in $W^{1,4}_0(Q;\R^2)$, with the
empty sum interpreted as zero. At fixed $k$ the gradients $DV_{k,S}$
are supported on pairwise disjoint squares up to null sets. We need
no disjointness between $DV_k$ and $DU_{k-1}$.
Hence $\B(P_k,V_k)=h_k$ a.e. on the whole plane, and
\[
 \B(P_k,U_k)=\B(P_k,U_{k-1})+h_k=F_{k+1}.
\]
In particular $\B(P_K,U_K)=g$. Expanding both changed coordinates
would produce the additional term $\B(\Delta P_k,V_k)$; the
equation just solved already includes it in $\B(P_k,V_k)$.

\section{The uniform bound on Dirichlet energies}\label{sec:energy}

The maps now give the required sum of Jacobians for $g$. We must
bound their energy independently of the number of steps. A point
can lie in selected squares at many successive thresholds, so the
new gradient of $U$ can contain contributions from many earlier
corrections. We need to control the whole gradient on the region
where we are still changing the maps.

The $L^4$ estimate in Lemma~\ref{lem:local} lets us do this. We
integrate $\abs{DU_k}^4/\lambda_k$ over $\Omega_k$. This choice
serves two purposes. At the expected gradient size $\sqrt{\lambda_k}$
the integrand has size $\lambda_k$, just like the energy density.
And since the threshold grows by a factor of $R$ at each step,
the contribution from the preceding step gains a factor of $1/R$.
We choose $R$ large enough to absorb that contribution. Finally,
we count the energy at each point just once, at the last stage when
the point belongs to a selected square.

\subsection{The constant on the old gradient}

We first estimate $\norm{DU_k}_{L^4(\Omega_k)}$ at a single stage.
The old gradient $DU_{k-1}$ enters twice: directly in
$DU_k=DU_{k-1}+DV_k$, and through the term
$-\B(\Delta P_k,U_{k-1})$ in the datum $h_k$ for the correction $V_k$.
We estimate $DV_k$ first to see why the coefficient of the old
gradient can be chosen independently of the threshold ratio $R$.

By disjointness and the local estimate,
\begin{align*}
 \norm{DV_k}_{L^4(\Omega_k)}^4
 &=\sum_{S\in\F_k}\norm{DV_{k,S}}_{L^4(S)}^4\\
 &\le C_1^4\lambda_k^{-2}\sum_{S\in\F_k}\norm{h_k}_{L^4(S)}^4
 =C_1^4\lambda_k^{-2}\norm{h_k}_{L^4(\Omega_k)}^4 .
\end{align*}
By \eqref{eq:increments}, \eqref{eq:delta} and \eqref{eq:error},
\[
 \norm{h_k}_{L^4(\Omega_k)}
 \le (R+1)\lambda_k\abs{\Omega_k}^{1/4}
   +(C_0+1)\sqrt{\lambda_k}\norm{DU_{k-1}}_{L^4(\Omega_k)} .
\]
Take fourth roots in the bound for $DV_k$, insert this estimate for
$h_k$ and use $DU_k=DU_{k-1}+DV_k$. The triangle inequality gives
\begin{equation}\label{eq:Ustep}
 \norm{DU_k}_{L^4(\Omega_k)}
 \le \alpha R\sqrt{\lambda_k}\abs{\Omega_k}^{1/4}
       +\beta\norm{DU_{k-1}}_{L^4(\Omega_k)},
\end{equation}
where we can take $\alpha=2C_1$ and $\beta=1+C_1(C_0+1)$. In particular $\beta$
is independent of $R$. This is where the scale $L=\sqrt{\lambda_k}$
in Lemma~\ref{lem:local} matters: the factor $L^{-1}$ in the solver
exactly cancels the scale of $D\Delta P_k$.

\subsection{The weighted fourth powers}

The coefficient $\beta$ in \eqref{eq:Ustep} need not be less than one,
so iterating this estimate directly could give a bound that grows
with the number of stages. We instead take fourth powers and divide
by $\lambda_k$. The term due to $G_k$ then contributes a multiple of
$\lambda_k\abs{\Omega_k}$, which we can sum by \eqref{eq:packing}.
The coefficient of the preceding stage's weighted fourth power
becomes $8\beta^4/R$. Since $\beta$ is independent of $R$, we can
make this coefficient at most $1/2$ and absorb the term after summing.

Put $a_{-1}=0$ and $a_k=\int_{\Omega_k}\abs{DU_k}^4\dx$ for
$0\le k\le K$. This quantity measures the whole current gradient on
the active set, rather than only the latest change. For $k\ge1$,
$\int_{\Omega_k}\abs{DU_{k-1}}^4\dx\le a_{k-1}$ by nesting, and for
$k=0$ the integral is zero. Applying $(s+t)^4\le8(s^4+t^4)$ for
$s,t\ge0$ to \eqref{eq:Ustep} gives
\begin{equation}\label{eq:rec}
 a_k\le 8\alpha^4 R^4\lambda_k^2\abs{\Omega_k}+8\beta^4a_{k-1}.
\end{equation}
For $k\ge1$ we have
$a_{k-1}/\lambda_k=R^{-1}a_{k-1}/\lambda_{k-1}$.
Divide \eqref{eq:rec} by $\lambda_k$ and sum, omitting the zero
initial term:
\[
 \sum_{k=0}^{K}\frac{a_k}{\lambda_k}
 \le 8\alpha^4 R^4 \sum_{k=0}^{K}\lambda_k\abs{\Omega_k}
    +\frac{8\beta^4}{R}\sum_{k=0}^{K-1}\frac{a_k}{\lambda_k}.
\]
Fix once and for all
\begin{equation}\label{eq:choice}
 R=\max\{2,C_0^2,16\beta^4\}.
\end{equation}
This choice is legitimate because $C_0,C_1$ and hence $\beta$ were
determined entirely by the local construction. Use this $R$ throughout
Sections~\ref{sec:dyadic} and~\ref{sec:iteration}. Since $a_k\ge0$,
\[
 \frac{8\beta^4}{R}\sum_{k=0}^{K-1}\frac{a_k}{\lambda_k}
 \le \frac12\sum_{k=0}^{K}\frac{a_k}{\lambda_k}
\]
with the left side zero when $K=0$. The factor $8\beta^4/R$ is
essential here. Subtracting the upper bound for this term gives
\begin{equation}\label{eq:fourth}
 \sum_{k=0}^{K}\frac{a_k}{\lambda_k}
 \le 16\alpha^4 R^4 \sum_{k=0}^{K}\lambda_k\abs{\Omega_k}
 \le 16\alpha^4 R^4\cdot 105 M.
\end{equation}
The argument does not require the areas $\abs{\Omega_k}$ to decay
at any prescribed rate from one threshold to the next.

\subsection{Where the gradients stop changing}

\begin{proof}[Conclusion of the proof of Proposition~\ref{prop:finite}]
Define the disjoint sets
\[
 E_k=\Omega_k\setminus\Omega_{k+1}\qquad (0\le k\le K).
\]
They cover $Q$ up to grid boundaries because $\Omega_0=Q$ and
$\Omega_{K+1}=\varnothing$. For $j>k$ both $D\Delta P_j$ and
$DV_j$ vanish a.e. off $\Omega_j\subseteq\Omega_{k+1}$. Thus
$DP_K=DP_k$ and $DU_K=DU_k$ a.e. on $E_k$.

On $E_k$ use $\abs{DP_k}^2\le C_0^2\lambda_k$ and the elementary
inequality $t^2\le\lambda_k+t^4/\lambda_k$, valid by considering
$t\le\sqrt{\lambda_k}$ and $t>\sqrt{\lambda_k}$ separately. We obtain
\begin{align*}
 \int_Q(\abs{DP_K}^2+\abs{DU_K}^2)\dx
 &=\sum_{k=0}^K\int_{E_k}(\abs{DP_k}^2+\abs{DU_k}^2)\dx\\
 &\le(C_0^2+1)\sum_{k=0}^K\lambda_k\abs{\Omega_k}
      +\sum_{k=0}^K\frac{a_k}{\lambda_k}\\
 &\le 105\bigl(C_0^2+1+16\alpha^4R^4\bigr)M
\end{align*}
by \eqref{eq:packing} and \eqref{eq:fourth}. Both maps have zero
trace on $Q$ and the equation was established in
Section~\ref{sec:iteration}. This proves \eqref{eq:finiteenergy}.
\end{proof}

\step{The role of the fourth power}
The final estimate is quadratic, but repeating \eqref{eq:rec} at
exponent two would give the old energy multiplied by a fixed constant
with no small factor after summation. The fourth power permits the
weight $1/\lambda_k$; this both converts fourth powers to energy on
$E_k$ and supplies the factor $1/R$ in the recurrence. The argument
does not claim a uniform unweighted $L^4$ bound in the final limit.

\section{Removing the two finite approximations}\label{sec:limits}

We have solved the equation for the dyadic averages of a finite
sum of atoms. To recover $f$, we first refine the grid on a fixed
square, keeping the list of atoms fixed. We then let the number of
atoms grow. The squares can now grow too, so we fix the additive
constants by subtracting the mean of each component over the same
unit square.

In both limits we must show that the equation survives weak
convergence of the gradients. For a general product of derivatives
this can fail. For a Jacobian, integration by parts leaves one
factor undifferentiated. Local compactness gives strong convergence
of this factor, which we can pair with weak convergence of the other.

\begin{lemma}\label{lem:weak}
Suppose $a_j\to a$ strongly in $L^2_{\mathrm{loc}}(\R^2)$ and
$\nabla b_j\rightharpoonup\nabla b$ weakly in $L^2$ on every bounded
square, where all functions belong to $W^{1,2}_{\mathrm{loc}}$.
Then $J(a_j,b_j)\to J(a,b)$ in distributions.
\end{lemma}

\begin{proof}
The claim is a standard and well-known application of the distributional formula
\[J(a,b)=\partial_1(a\partial_2 b)-\partial_2(a\partial_1 b).\]
\end{proof}

\subsection{First limit: a fixed list of atoms}

Keep the particular finite sum \eqref{eq:finite} and $Q$ given by
Lemma~\ref{lem:grid}. The dyadic averages $g_m$ converge to $f$ a.e.
by the standard Lebesgue differentiation theorem for balls.
Indeed, for a Lebesgue point $x\in Q$ off the grid boundaries, let
$D_m$ be the dyadic square of depth $m$ containing $x$. Although
$D_m$ need not be centred at $x$, it lies in the ball
$B_m=B(x,\sqrt2\,\ell(D_m))$ of area $2\pi\abs{D_m}$. Thus
\[
 \abs{g_m(x)-f(x)}
 \le \frac{1}{\abs{D_m}}\int_{D_m}\abs{f(y)-f(x)}\,dy
 \le \frac{2\pi}{\abs{B_m}}\int_{B_m}\abs{f(y)-f(x)}\,dy
 \longrightarrow 0.
\]
Outside $Q$ both functions vanish a.e. Since
$\abs{g_m}\le\norm f_\infty\mathbf 1_Q$, dominated convergence gives
$g_m\to f$ in $L^1(\R^2)$.

By Proposition~\ref{prop:finite}, let $(P^{(m)},U^{(m)})$ solve the
equation for $g_m$. The energy bound and Poincar\'e on $Q$ give a
bounded sequence in $W^{1,2}_0(Q;\R^2)$ for each map. The Poincar\'e
constant may depend on $Q$ here, since $Q$ stays fixed.

By weak compactness and the Rellich theorem we may take a common
subsequence converging weakly in $W^{1,2}_0(Q)$ and strongly in
$L^2(Q)$ to maps $P,U$. The zero extensions converge in the same
respective senses on the plane, as zero extension is a bounded linear
operator on these spaces. Applying Lemma~\ref{lem:weak} to each
scalar pair gives, for every test function $\varphi$,
\[
 \langle\B(P,U),\varphi\rangle
 =\lim_m\langle\B(P^{(m)},U^{(m)}),\varphi\rangle
 =\lim_m\int_{\R^2}g_m\varphi\dx
 =\int_{\R^2} f\varphi\dx .
\]
Both sides of the equation are in $L^1$, so $\B(P,U)=f$ almost
everywhere. Weak lower semicontinuity of the squared norm of the
pair of gradients gives
\begin{equation}\label{eq:finallimit}
 \int_{\R^2}\bigl(\abs{DP}^2+\abs{DU}^2\bigr)\dx
 \le C\sum_{i=1}^{N}\abs{c_i}.
\end{equation}
The constant from the $Q$-dependent Poincar\'e inequality has not
entered this energy estimate.

\subsection{Second limit: the full Hardy datum}

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:main}]
Return to the original $f\in\HH(\R^2)$ and the decomposition fixed
in Section~\ref{sec:finite-atoms}. For each $f_N$ in \eqref{eq:atomic}, apply the first
limit to obtain $P^N,U^N$ satisfying $\B(P^N,U^N)=f_N$ and
\[
 \int_{\R^2}\bigl(\abs{DP^N}^2+\abs{DU^N}^2\bigr)\dx
 \le C\sum_{i=1}^N\abs{c_i}\le C C_{\rm at}\norm f_{\HH(\R^2)}.
\]
The root squares may now vary with $N$. To control additive constants,
subtract from each component its mean over the unit square
$Q_*=(-1/2,1/2)^2$. Retain the same notation for the normalized maps.
Neither gradients nor the Jacobian equation change.

Fix $S_j=(-j,j)^2$ for a positive integer $j$. For any normalized
component $z$ we have $\av z{Q_*}=0$, so
\[
 \abs{\av z{S_j}}
 =\absb{\av{\av z{S_j}-z}{Q_*}}
 \le\abs{Q_*}^{-1/2}\norm{z-\av z{S_j}}_{L^2(S_j)} .
\]
By the triangle inequality and then Poincar\'e,
\begin{align*}
 \norm z_{L^2(S_j)}
 &\le \norm{z-\av z{S_j}}_{L^2(S_j)}
           +\abs{S_j}^{1/2}\abs{\av z{S_j}}\\
 &\le \left(1+\sqrt{\abs{S_j}/\abs{Q_*}}\right)
        \norm{z-\av z{S_j}}_{L^2(S_j)}
 \le C_j\norm{\nabla z}_{L^2(S_j)} .
\end{align*}
Thus the maps are uniformly bounded in $W^{1,2}(S_j)$ for each fixed
$j$. Extract a subsequence on $S_1$, then a further one on $S_2$,
and continue. The diagonal subsequence converges weakly in $W^{1,2}$
and strongly in $L^2$ on every $S_j$. The local limits agree on
overlaps by uniqueness of the strong $L^2$ limit. They define maps
$P,U$ on the whole plane.

For any test function take $j$ large enough that $S_j$ contains its support.
Lemma~\ref{lem:weak} and $f_N\to f$ in $L^1$ yield $\B(P,U)=f$
in distributions. For each $j$, lower semicontinuity gives
\[
 \int_{S_j}(\abs{DP}^2+\abs{DU}^2)\dx
 \le\liminf_N\int_{S_j}(\abs{DP^N}^2+\abs{DU^N}^2)\dx
 \le C C_{\rm at}\norm f_{\HH(\R^2)},
\]
where the lower limit is along the selected subsequence. Letting
$j\to\infty$ by monotone convergence gives the same bound on the plane.
Thus the maps belong to $\W$ and the distributional identity holds
a.e. Taking $u=(P_1,U_1)$, $v=(P_2,U_2)$ in \eqref{eq:reorder}
proves \eqref{eq:goal}.
\end{proof}

\section*{Disclosure of AI use}
The proof of Theorem 1 was devised by ChatGPT 6.3 Astra after prompting by the human author. The current version of the text is a collaborative effort of the human author and ChatGPT 6.3 Astra.

\end{document}